\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[letterpaper,margin=1.15in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,55,100}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\indep}{\mathrel{\perp\!\!\!\perp}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\OA}{OA}
\newcommand{\spec}{\mathcal Q}

\hypersetup{
  pdfauthor={Junho Yeo},
  pdftitle={Fixed Secret Sizes in Graph Secret Sharing: Entropy Gaps Under Imperfect Recovery and Privacy},
  pdfsubject={Research preprint, version 1.0},
  pdfkeywords={entropy, graph access structures, orthogonal arrays, perfect secret sharing}
}
\begin{document}
\title[Fixed secret sizes in graph secret sharing]{Fixed Secret Sizes in Graph Secret Sharing:\\
Entropy Gaps Under Imperfect Recovery and Privacy}
\author{Junho Yeo}
\address{Independent Researcher}
\email{i@junho.io}
\urladdr{https://orcid.org/0009-0005-7827-6941}
\date{December 23, 2026 (v1.0)}
\thanks{This preprint integrates and extends the author's earlier work on
forests (v1.1, \href{https://doi.org/10.5281/zenodo.25498151}{doi:10.5281/zenodo.25498151})
and substituted trees (v1.0, \href{https://doi.org/10.5281/zenodo.25504101}{doi:10.5281/zenodo.25504101}).
Section~\ref{sec:intro} describes the overlap and the additional results.}
\begin{abstract}
How large must a secret be to attain the optimal ratio of largest
share entropy to secret entropy? We prove that, for every nontrivial
finite monotone access structure and every fixed uniform secret
alphabet, allowing vanishing decoding error and information leakage
does not lower the infimum over finite perfect schemes. This infimum
equals the minimum over perfect schemes with countable shares. The
proof approximates a given countable perfect law by finite perfect
laws without changing the secret alphabet.

For graph access structures we characterize the optimal secret
sizes on forests and, at prime-power sizes, on trees with complete
multipartite substitutions and private witnesses. Arithmetic and
orthogonal-array obstructions give explicit entropy gaps under
nonzero error and leakage, independently of the share alphabets.
Two ten-vertex graphs with the same labeled degrees, clique number
and unrestricted optimum require two and four fair bits, respectively.
On the four-vertex path with a one-bit secret, we prove that at least
one middle share has entropy at least that of a uniform ternary symbol.
This matches the classical upper bound without assuming any limit on
the number of share symbols.
\end{abstract}

\maketitle

\section{Which secret sizes attain the optimum?}\label{sec:intro}

Suppose a graph admits perfect secret sharing with no share entropy
larger than three halves of the secret entropy. Can it do so with two
fair bits? Table~\ref{tab:pair} gives opposite answers for two graphs
with the same degree at every labeled vertex, the same clique number,
and the same optimal entropy ratio.

\begin{table}[!ht]
\centering
\caption{Two graphs of ratio $3/2$. Each entry in the middle columns
lists the sizes of the parts joined to that witness.}\label{tab:pair}
\begin{tabular}{@{}ccccc@{}}
\toprule
Graph & $y_1$ & $y_2$ & Largest part count & First block \\
\midrule
$G_3$ & $1,1,2$ & $1,1,2$ & 3 & 2 bits \\
$G_4$ & $1,1,1,1$ & $2,2$ & 4 & 4 bits \\
\bottomrule
\end{tabular}
\end{table}

\begin{example}[Same degrees, different optimal lengths]\label{ex:matched}
Take the complete multipartite graph on eight vertices with four
singleton parts and two doubletons. Add two nonadjacent vertices
$y_1,y_2$, called witnesses. Assign each part to one witness and join
all its vertices to that witness alone among the two. To pass from
$G_3$ to $G_4$, exchange a doubleton for two singletons. Each witness
still has degree four; the singleton vertices have degree eight and
the other four have degree seven. The original six parts give a
clique of size six, whereas a clique with a witness has size at most
five. For a uniform two-bit secret, $G_3$ attains $3/2$ exactly. On
$G_4$ even allowing error probability $0.001$ per edge and leakage
$0.001$ nats per independent set, the ratio must exceed $1.52622$
(Section~\ref{sec:arrays}). Neither bound imposes a limit on the
share alphabets.
\end{example}

The distinction matters because entropy alone does not bound the
number of possible share values from above. On the four-vertex path,
four equally likely secrets suffice for ratio $3/2$~\cite{CDGV}.
With six secrets this ratio cannot even be approached, regardless of
the share alphabets. We ask when an optimal entropy ratio determines
a restriction on the secret alphabet, how much the restriction costs,
and whether it persists if recovery and privacy need hold only in the
limit.

\subsection{The model}
Let $G$ be a finite simple graph with at least one edge. A perfect
scheme consists of finite random variables $S$ and $(X_v)_{v\in V(G)}$,
with $H(S)>0$, satisfying
\[
\begin{gathered}
 H(S\mid X_u,X_v)=0\quad(uv\in E(G)),\\
 I(S;X_A)=0\quad(A\text{ independent in }G).
\end{gathered}
\]
Here $X_A$ denotes the tuple of shares in $A$. Unless a base is indicated, logarithms are natural and entropies
are in nats. The support consists of symbols of positive
probability; unused symbols never count. We allow arbitrary finite joint laws. Let $U_A$ be the uniform law on
a nonempty finite set $A$ and $\|P-Q\|_{\rm TV}=\tfrac12\sum_x|P(x)-Q(x)|$.
Write
\[
 \rho=\frac{\max_v H(X_v)}{H(S)},\quad
 \sigma(G)=\inf\rho,\quad
 \sigma_q(G)=\inf_{|\supp S|=q}\rho.
\]
The infima range over perfect schemes on $G$, with $q\ge2$. We call
$\spec(G)=\{|\supp S|:\rho=\sigma(G)\}$ the \emph{support spectrum}.
Attainment concerns
the entropy ratio of one finite scheme, with no limiting operation.

For approximate schemes $S$ is uniform on $[q]=\{1,\ldots,q\}$.
We allow error probability at most $\eta$ for a decoder on each edge
and leakage $I(S;X_A)\le\lambda$ for each independent set. Both are
unconditional bounds; the share alphabets need not be bounded along
a sequence. Write $\widetilde\sigma_q$ for the infimum of $\liminf\rho$
over sequences with both defects tending to zero. Put
\begin{equation}\label{eq:defects}
\begin{gathered}
 d=\ln q,\quad b=\eta+\sqrt{\lambda/2},\qquad
 f=H_{\rm bin}(\eta)+\eta\ln(q-1),\\
 L=\lambda+f,\qquad 0\le\eta\le1-1/q,
\end{gathered}
\end{equation}
where $H_{\rm bin}$ is binary entropy in nats. With fixed $q$, vanishing
error and vanishing conditional secret entropy are equivalent by Fano's
inequality and the bound $1-\max p_s\le-\ln\max p_s\le H(p)$ on
posterior error. At zero defects one may pass to the uniform prior
without increasing the ratio (Section~\ref{sec:core}).

\subsection*{A. Exact spectra}
For a forest let a \emph{core} be a nonempty connected vertex set $C$
such that every $v\in C$ has a neighbor outside $C$. Let $c=c(G)$ be
the maximum size of a core. Isolated vertices do not affect $c$.

\begin{theorem}[Forest spectrum]\label{thm:forest}
If $G$ is a finite forest with an edge, then
\[
 \sigma(G)=2-\frac1c,\qquad
 \boxed{\displaystyle\spec(G)=\{t^c:t\in\Z,\ t\ge2\}.}
\]
In every attaining scheme the secret is uniform and, writing
$|\supp S|=t^c$, every vertex belonging to a maximum core has a
uniform share on $t^{2c-1}$ symbols. Conversely, for each integer
$t\ge2$ the optimum is attainable with $t^c$ possible secrets and no
share using more than $t^{2c-1}$ symbols.
\end{theorem}

For trees the ratio formula is due to Csirmaz and Tardos~\cite{CT}. Our
converse has to justify replacing entropy by log support size. We
prove uniformity under the weaker hypothesis of equality in a sum
bound, without assuming that the summands agree. The resulting
support sizes are classified by integer factors on the edge cuts
of a tree (Theorems~\ref{thm:core} and~\ref{thm:cuts}). Only then
does $m^c=q^{2c-1}$, for a common maximum-core support $m$, give the
power condition. Stars have $c=1$ and paths on at least four vertices
have $c=2$. Every $c$ occurs by adjoining one leaf at each vertex of
a tree of order $c$.

\emph{Substitutions.}
For the second family, let $T$ be a tree on $c\ge1$ vertices. For each vertex $i$ take a
nonempty graph $H_i$ on a disjoint set of vertices. Join all vertices
in $H_i$ to all vertices in $H_j$ if $ij\in E(T)$, and add a vertex
$y_i$ adjacent to all of $H_i$ and to no other vertex. There are no
edges between the witnesses $y_i$. We call the resulting graph a \emph{witnessed substitution} $G$
and write $\alpha=2-1/c$. If all modules are complete multipartite,
let $k$ be the largest number of parts in a module.

\begin{theorem}[Substitution spectrum]\label{thm:classification}
The unrestricted optimum is $\alpha$ if all modules are complete
multipartite, and is at least $2-1/(c+1)$ otherwise. In the former
case, for every prime power $q$,
\begin{equation}\label{eq:prime}
 \boxed{\displaystyle \sigma_q(G)=\alpha\quad\Longleftrightarrow\quad
  q=t^c>k\text{ for an integer }t\ge2.}
\end{equation}
For complete multipartite modules the numerical conditions remain
necessary at arbitrary sizes, and whenever $\sigma_q(G)=\alpha$ a
finite scheme attains $\alpha$.
\end{theorem}

\begin{corollary}[Optimal lengths for substitutions]\label{cor:length}
In the complete multipartite case, independent uniform draws from an
alphabet of size $p^a$, $p$ prime, attain $\alpha$ at exactly the
positive lengths $n$ with $c\mid an$ and $p^{an}>k$. For fair bits
the first length is $c\lceil\log_2(k+1)/c\rceil$.
\end{corollary}

In Table~\ref{tab:pair}, $T$ is an edge, and the modules are the two
sets of four vertices assigned to the respective witnesses. The
criterion requires a square strictly exceeding three or four,
respectively. At $q=4$, the bound~\eqref{eq:parts-gap} gives
$\sigma_4(G_4)\ge3/2+\ln(9/8)/(2\ln4)$.

\subsection*{B. Quantitative obstructions}
For $c\ge2$, optimality further requires an index-one orthogonal
array with $q^2$ rows, $k+1$ columns and strength two. If the array
is absent, we prove
\[
 \sigma_q(G)-\alpha\ge\frac{-\ln(1-1/(kq))}{c\ln q}.
\]
For example, for odd $c\ge3$, take $q=21^c$ and a module with
$k=q-1$ parts. Both numerical tests pass, but completing the required
array would contradict the Bruck--Ryser theorem. For $c=1$ the witness
itself provides one more column. We give a six-secret example on a
triangle in Section~\ref{sec:arrays}. We do not assert sufficiency of
the local array for all substitutions.

Theorem~\ref{thm:tables} gives a criterion for arbitrary
sizes using compatible decoder tables and at most $c-1$ real mixture
parameters. This does not reduce to a numerical test in $q$ and $k$.

For a forest or a transversal, a nonpower $q$ gives the independent
arithmetic obstruction of Theorem~\ref{thm:gap}:
\begin{align*}
 \rho&\ge 2-1/c+\frac{1}{72c^3(q+1)q^{1/c}d}\\
 &\qquad-\frac{2(c-1)L+(11+5d)b}{cd} .
\end{align*}
The sharper fractional bound in~\eqref{eq:fractional} counts possible
neighbors before averaging over secrets. For one bit, counting the
three heaviest columns instead yields the exact cost
$\sigma_2(P_4)=\log_2 3$ and a forest threshold at six consecutive
vertices (Theorem~\ref{thm:onebit}).

\subsection*{C. Robustness at fixed secret size}
Theorem~\ref{thm:limit} proves for every nontrivial finite monotone access
structure that
\[
 \widetilde\sigma_q=\sigma_q=\min_{\text{countable perfect schemes}}\rho.
\]
The issue is the reverse approximation. A countable limiting scheme
can be truncated, but the truncated scheme need not be perfect. We
restore privacy successively on every unauthorized set while keeping
recovery exact. The construction preserves the secret size and
approximates the joint law, not just the normalized entropy vector.
We give this argument first in Section~\ref{sec:limits} because it
does not rely on the graph results. For our two families with
optimum $\alpha=2-1/c$ we also prove
\[
 \widetilde\sigma_q=\alpha\quad\Longleftrightarrow\quad
 \sigma_q=\alpha\quad\Longleftrightarrow\quad q\in\spec(G).
\]
Finite attainment here is a separate consequence of core equality.
Theorem~\ref{thm:joint} controls the whole joint law on a nearly
tight core after recoding its witnesses, even if the marginal
entropies are unequal. Section~\ref{sec:blocks} addresses the
different regime in which the secret alphabet grows.

\subsection{Relation to earlier results}
Liu and Bi~\cite[English summary]{LB} report a characterization of trees
with optimal information rate $2/3$ and exclude optimal rates strictly
between $3/5$ and $2/3$. In the entropy model used here, the optimal
information rate is $1/\sigma(G)$.
Csirmaz and Tardos~\cite[Definition~1.1, Lemma~2.1 and Theorem~1.3]{CT}
introduced the core condition used here, proved the sum bound for
general graph cores, and obtained the optimal entropy ratio on trees
with a linear realization of secret dimension $c$. Their star packing
and recurrence underlie the construction in Section~\ref{sec:forests}.
The ratio formula is theirs. For the four-vertex path, Capocelli
et al.~\cite[Corollaries~4.1--4.2 and Remark~2]{CDGV} already gave
the middle-share bounds and constructions for every square.\footnote{The
separate biased binary example at the end of Remark~2 in~\cite[p.~164]{CDGV}
does not give equality under perfect privacy. With $0<p<1/2$, its displayed
law has $\Pr(A=0\mid S=0)=1/2$ and
$\Pr(A=0\mid S=1)=p/(2(1-p))$, so even $A$ alone is not private.
The square construction earlier in that remark is unaffected.}
Related lower bounds use matched independent sets~\cite{CL};
at the ideal ratio the uniformity of an endpoint share also follows
from the atom bound for a private recovering pair~\cite[Theorem~1]{HCGU}.

For one bit on four vertices, the ternary upper bound is classical:
Brickell and Stinson~\cite[Example~3.1 and remarks, pp.~164--165]{BS}
restrict their six-cycle construction to the path (their $P_3$
counts edges). Yamamoto~\cite[Lemmas~2--3, rule (F1)]{Yamamoto}
derives the four- and five-site structure and the six-site obstruction
under alphabet caps. Our converse in Theorem~\ref{thm:onebit} derives
the ternary cap from the Shannon entropy ceiling. A lower bound of
three on the number of possible symbols would not suffice.

The distinction between entropies and cardinalities matters here.
In the log-cardinality convention used, for example, in~\cite{BDSV},
a largest share support $M$ satisfying
$\log M/\log q=(2c-1)/c$ automatically gives $M^c=q^{2c-1}$.
Fixed secret sizes have also been studied for local bounds
in~\cite[Section~4]{FRR}. In the entropy formulation, replacing
$H(X)$ by $\log|\supp X|$ is unwarranted until uniformity has
been proved. Our converse works at sum equality before the individual
entropies are fixed. It does not assume a common alphabet, an underlying
field or independence of all pairs of core shares.

For substitutions, the one-module case belongs to the classical
classification of ideal graph schemes and their constructions from
strength-two arrays~\cite{BD,BS}. Multipartite graph decompositions
already give $2-1/c$ over sufficiently large alphabets~\cite{BDSV}.
Root $T$ in each of the $c$ possible ways. For each root, cover the
graph by one subgraph per module, with an extra part consisting of
its witness and child modules. Omit
edges inside this extra part from that piece. A module appears in its own piece and, unless it is the root, in its
parent's piece. Thus it has load $2c-1$ for $c$ secret coordinates.
The field implementation needs a coordinate field of order at least
$k+1$; the construction in this
paper only requires $t^c>k$ when $t$ is a prime power.

D'Arco et al.~\cite[Definition~2, pp.~64:5--64:6]{ProbSS} allow
reconstruction errors with per-secret guarantees, perfect privacy
and worst-case share lengths. We bound average error per edge under
a uniform prior, allow mutual information leakage and charge Shannon
entropy. Kaced~\cite{Kaced} studies relative defects. Definition~2.1
of the extended version takes growing secret entropy; Theorem~4.3
reduces to a bit but retains the share-entropy ceiling, not the rate.
Peng~\cite[Theorem~1.1 and Corollary~1.2]{Peng} and
Koide~\cite[Theorem~1.1]{Koide} give realization results for normalized
almost entropic vectors using sufficiently long secrets. Both also truncate countable inputs to place entropy vectors in a
closed cone. Such truncation need not preserve recovery, and realization
at growing lengths need not preserve the secret size.

Chor and Kushilevitz~\cite[Theorem~1]{ChorK} exclude countable
shares for a countably infinite secret domain under their hypotheses.
Csirmaz~\cite[Definitions~2.5, 2.6 and 2.8]{Infinite} treats general
probability spaces. Theorem~\ref{thm:limit} approximates the given
law by finite perfect laws in total variation and all joint entropies
while keeping the same $q$ secrets. The proof is independent of the
realization results.

\subsection{Relation to the two preprints}
This article integrates and extends two earlier preprints by the
author. It reuses their statements, proofs and examples where noted;
the common results are not separate contributions of this article.
The forest preprint~\cite{ForestPreprint} contains the core equality,
cut classification, forest spectrum, marginal stability, perfect-law
arithmetic gap and forest block results. The substitution
preprint~\cite{TreePreprint} contains the prime-power criterion,
finite attainment at the optimum, the matched examples, composite
constructions, an earlier array bound and the fixed-size cost
correction. Beyond these versions we give the general fixed-size
repair theorem, the noisy arithmetic, clique and array estimates,
the exact one-bit path cost, the compatible-table criterion,
joint stability and the prescribed-source substitution result.

\section{Finite repair at fixed secret size}\label{sec:limits}

The next result does not require a core or even a graph. Let $V$ be
a finite participant set and $\mathcal E$ a nonempty antichain of
nonempty subsets of $V$. A set is qualified if it contains a member
of $\mathcal E$ and otherwise is private. Require recovery on each
$e\in\mathcal E$ and privacy of each private view. This includes
all nontrivial finite monotone access structures. Use the definitions
of Section~\ref{sec:intro} with these sets in place of edges and
independent sets. The secret stays uniform on $[q]$, $q\ge2$.

\begin{theorem}[Fixed-alphabet closure]\label{thm:limit}
For every such access structure,
\begin{equation}\label{eq:closure}
 \widetilde\sigma_q=\sigma_q=
 \min_{\text{countable perfect schemes}}\rho ,
\end{equation}
where countable shares have finite entropy. The first value is
unchanged if each approximant must have zero leakage or zero error,
or both. Every countable perfect law can be approximated in total
variation and in every joint entropy by finite perfect laws, allowing
extra share symbols. The theorem does not assert a finite minimizer.
\end{theorem}

Truncation to one overflow symbol preserves privacy but can destroy
recovery. Deleting the overflow rows preserves recovery but can
destroy privacy. We use the second operation and repair its privacy
defects one view at a time. Revealing a common flag for the repair
rows would defeat the purpose: the view being repaired must sometimes
see exactly its old symbols.

\subsection{An exact finite correction}
Let $N$ count the nonempty private sets, $d_v$ count the members
of $\mathcal E$ containing $v$, and put
\[
 B_0=\sum_{e\in\mathcal E}(|e|-1),\quad
 C=(q-1)q^{B_0}(2^N-1),\quad C_v=Nq^{d_v}.
\]
For conditional laws $P_s$ write $P_s^A$ for their projections.

\begin{lemma}[Repair by reusing symbols]\label{lem:repair}
Suppose finite conditional laws $P_s$ have exact recovery. Put
$\Delta=\max_{A,s,t}\|P_s^A-P_t^A\|_{\rm TV}$ over private $A$.
There is a perfect scheme with conditional laws
$(1-\beta)P_s+\beta R_s$, where $\beta\le C\Delta$ is common to all
secrets. At most $C_v$ new symbols are needed at vertex $v$.
\end{lemma}
\begin{proof}
Start with measures $F_s=P_s$ of equal mass $w=1$. In increasing
order of size, process each nonempty private set $A$. At this stage
all proper projections of $F_s^A$ agree across $s$. On the current
alphabet, including all symbols introduced earlier, put
\[
 M(x)=\max_s F_s^A(x),\qquad z=\sum_x M(x)-w.
\]
If $z=0$ the projections already agree. Otherwise the laws
$L_s=(M-F_s^A)/z$ have the same projections on every proper subset
of $A$: project the single measure $M$, not a maximum of projections.

Identify the secrets with $\Z/q\Z$. For each $e\in\mathcal E$
independently given $s$, draw a uniform tuple on $e$ summing to $s$
modulo $q$. Write $Z_v$ for the vector of entries at $v$. Every
private set sees independent uniform entries since it omits at least
one coordinate of every tuple. Independently of these draws given $s$,
draw $Y_A\sim L_s$. Construct a row with law $Q_s$ as follows:
\begin{itemize}
\item At $v\in A$ with $Z_v=0$, output the old symbol $Y_v$.
\item Everywhere else output a fresh symbol specifying the current
step and $Z_v$.
\end{itemize}
Every $e$ has a participant outside $A$, so it sees a fresh symbol.
In a row with a current tag all other entries on $e$ without that tag
stand for zero vectors. Adding the corresponding coordinates recovers
$s$. Earlier rows use the previous decoders. Equivalently, the most
recent tag visible on $e$ identifies the decoding rule.

If a private set $B$ does not contain $A$, it sees at most a proper
projection of $Y_A$, so $Q_s^B$ is the same for every secret. This
covers all previously repaired views. On $A$, only the all-zero
pattern can reveal the full old tuple. Its probability is
$p_A=q^{-\sum_{v\in A}d_v}\ge q^{-B_0}$. Add $(z/p_A)Q_s$ to $F_s$.
On old tuples of $A$ this changes the projection to
$F_s^A+zL_s=M$; all other patterns were already secret-independent.

For the cost, let $D$ be the maximum half-$\ell^1$ difference
of current private projections before the step. Comparing $M$ with
one fixed $F_t^A$ gives $z\le(q-1)D$. For a private $B\supseteq A$,
only the all-zero pattern on $A$ contributes to the difference of the
added measures on $B$. The other participants in $B$ then see fresh
independent uniform vectors of common law $U$, so this difference is
\[
 z(L_s-L_t)\otimes U=-(F_s^A-F_t^A)\otimes U.
\]
Thus the next maximum is at most $2D$. The total mass added is at
most $(q-1)q^{B_0}\sum_{i=0}^{N-1}2^i\Delta=C\Delta$. Normalize by the
common final mass. Each step used at most $q^{d_v}$ fresh symbols at
$v$, as asserted.
\end{proof}

\subsection{Closure and attainment on countable alphabets}
\begin{proof}[Proof of Theorem~\ref{thm:limit}]
First minimize over approximating sequences. The additive construction
in the lemma supplies a finite upper bound. By diagonal selection
choose finite schemes with maximum errors and leakages tending to zero
and ratios tending to $\widetilde\sigma_q$: at step $n$ choose a
sequence within $1/n$ of the infimum and a late term within $1/n$ of
its lower limit with both defects at most $1/n$.

There is a common entropy ceiling $h$ on individual shares. Relabel
each share in each scheme in decreasing order of mass. A rank above
$m$ has mass at most $1/(m+1)$, so
\[
 \Pr\{\text{some rank exceeds }m\}\le |V|h/\ln(m+1).
\]
On the countable joint alphabet choose a subsequence converging at
every atom. Restriction to finite boxes and this tail bound give
mass one and total variation convergence. Pinsker's inequality passes
privacy to the limit. Two positive limiting atoms agreeing on a
qualified set but not on the secret would force decoding error bounded
away from zero. Fatou's lemma applied to $-p\ln p$ gives a perfect
countable law with no share entropy above $\widetilde\sigma_q\ln q$.

Conversely, fix any perfect countable law. Discard rows with some
rank above $m$. The largest conditional loss $\tau$ over secrets
satisfies, writing $p_{v,i}$ for the original rank probabilities,
\[
 \tau\ln(m+1)\le q\sum_v\sum_{i>m}p_{v,i}\ln(1/p_{v,i})\to0.
\]
By additional random thinning within each secret, make the acceptance
probability exactly $t=1-\tau>0$ for every secret. The accepted laws
$P_s$ recover exactly. Each $tP_s^A$ is dominated by the same original
private marginal, with missing mass $\tau$, so $\Delta\le\tau/t$.
Apply Lemma~\ref{lem:repair}. The new joint law is within
$\tau+\beta$ in total variation of the original, using distinct new
symbols. For any tuple $X_J$ of shares (optionally including $S$),
let $m_v=m$ for shares and $m_S=q$, $C_S=0$. Then
\begin{equation}\label{eq:repair-cost}
 H(X'_J)\le H_{\rm bin}(\beta)+(1-\beta)H(X_J)/t
       +\beta\sum_{v\in J}\ln(m_v+C_v).
\end{equation}
Indeed, conditioning on acceptance costs at most the factor $1/t$,
and revealing the mixture indicator for this entropy estimate costs
at most its binary entropy. Since $\beta\le C\tau/t$, the right side
tends to $H(X_J)$. Fatou gives the matching lower limit. Thus
$\sigma_q$ is at most every countable cost. Constant finite sequences
give $\widetilde\sigma_q\le\sigma_q$, closing the chain.
\end{proof}

\subsection{A uniform estimate for arbitrary access structures}
The preceding tail convergence need not be uniform over all laws
with bounded entropy. A choice of cutoff gives a uniform repair rate.

\begin{corollary}\label{cor:global-cost}
Fix the access structure, $q$ and an entropy ceiling $h$ for single
shares. With uniform secret, error at most $\eta$ on each minimal
qualified set and leakage at most $\lambda$ on each private set, put
$\theta=q|\mathcal E|\eta+\sqrt{q\lambda}$. As $\theta\downarrow0$,
there exist finite perfect schemes increasing no individual entropy by
more than $O_{\mathcal E,q,h}(1/\ln(1/\theta))$, independently of the
original share alphabets.
\end{corollary}
\begin{proof}
For each private view the sum over secrets of squared total variation
distances from its unconditional law is at most $q\lambda/2$ by
Pinsker. The maximum pairwise distance is thus at most $\sqrt{q\lambda}$.
Delete all incorrectly decoded rows and all rows in which some
$J_v=-\ln p_v(X_v)$ exceeds $u$. As before let $\tau(u)$ be the
largest conditional deletion probability. Then
\[
 \sqrt{q\lambda}+\tau(u)\le\theta+q\sum_v\Pr(J_v>u).
\]
Average $u$ times this inequality on $[\theta^{-1/4},\theta^{-1/2}]$
with density proportional to $1/u$. Since the tail integral of $J_v$
is its mean, some cutoff satisfies
\[
 u(\sqrt{q\lambda}+\tau(u))\le
 \sqrt\theta+4q|V|h/\ln(1/\theta)=:r.
\]
Thin to common acceptance $t=1-\tau(u)$. Subtracting the rejected
submeasures, each of mass $1-t$, gives
$\Delta\le(\sqrt{q\lambda}+1-t)/t$. Consequently $1-t\le r/u$,
$\beta\le Cr/(ut)$, and $m_v\le e^u$. In~\eqref{eq:repair-cost}
the last term for one share is $O(r)$; the binary entropy term is
$o(r)$ since $u\ge\theta^{-1/4}$. This proves the claim.
\end{proof}

\section{Equality on a connected core}\label{sec:core}

Let $T$ be a tree on a nonempty set $C$ of $k$ vertices. For each
$v\in C$ let $X_v$ be a core variable and $Y_v$ a witness variable.
Write $X_A=(X_v)_{v\in A}$ and similarly for $Y_A$, with the empty
tuple constant. We abbreviate $A\setminus\{v\}$ to $A-v$. A tuple is
\emph{private} if it is independent of $S$ and \emph{recovers} if it
determines $S$. We use only the following conditions:
\begin{equation}\label{eq:core-hyp}
\begin{aligned}
 &Y_C\ \text{and}\ (X_v,Y_{C-v})\ \text{are private} &&(v\in C),\\
 &(X_v,Y_v)\ \text{recovers} &&(v\in C),\\
 &(X_u,X_v)\ \text{recovers} &&(uv\in E(T)).
\end{aligned}
\end{equation}
For example, take a connected vertex set in a graph and choose distinct,
pairwise nonadjacent witnesses outside it, each adjacent to its own
vertex and to no other vertex of the set. One may use any spanning tree
of the set in~\eqref{eq:core-hyp}. There is no restriction on additional
edges within $C$.

The connected-set bound of Csirmaz and Tardos~\cite{CT} concerns the
sum of the core entropies. We keep the sum as the objective in the
equality analysis: the individual entropies need not be equal.

\begin{theorem}[Equality in the core bound]\label{thm:core}
Assume~\eqref{eq:core-hyp} for finite random variables, with
$d=H(S)>0$ and $q=|\supp S|$. Then
\begin{equation}\label{eq:core-bound}
 \sum_{v\in C}H(X_v)\ \ge\ (2k-1)d .
\end{equation}
At equality, $S$ and every $X_v$ are uniform on their respective supports.
Moreover, for every $D\subseteq C$ and every supported value of
$(S,Y_{C\setminus D})$, the conditional law of $X_D$ is uniform on
exactly $q^{|D|}$ points.

In particular, if $H(X_v)\le (2-1/k)d$ for every $v\in C$, there is
an integer $t\ge2$ such that
\[
 q=t^k,\qquad m_v:=|\supp X_v|=t^{2k-1}\quad(v\in C).
\]
\end{theorem}

\begin{proof}
We first compare two expansions of $H(X_C\mid S)$. Vanishing of
the slack terms gives conditional uniformity. To remove the conditioning,
we split the core at an edge and use independence of its endpoints.

\emph{Two chain rules.}
Suppose $(U,W)$ and $(V,W)$ are private, while $(U,V,W)$ recovers.
Expanding $I(U;V,S\mid W)$ in two orders gives
\begin{equation}\label{eq:core-shift}
 I(U;V\mid S,W)=I(U;V\mid W)+d .
\end{equation}
Root $T$ at $o$ and order its vertices with parents before children.
For $v\ne o$ write $p(v)$ for its parent and $P_v$ for the earlier
vertices other than $p(v)$. Apply~\eqref{eq:core-shift} on the tree
edges with $W$ constant. Since each $X_v$ is private, the chain rule gives
\begin{equation}\label{eq:core-tree}
\begin{aligned}
 H(X_C\mid S)
 &=\sum_{v\in C}H(X_v)-(k-1)d-\sum_{uv\in E(T)}I(X_u;X_v)\\
 &\quad-\sum_{v\ne o}I(X_v;X_{P_v}\mid S,X_{p(v)}).
\end{aligned}
\end{equation}
Independently order the witnesses, and let $F_v$ consist of the indices
before $v$ in this order. Expand $I(X_C;Y_C\mid S)$ one witness at a time.
In its $v$th term first take $X_v$, then the other core variables.
Using~\eqref{eq:core-shift} with $(U,V,W)=(X_v,Y_v,Y_{F_v})$ gives
\begin{equation}\label{eq:core-witness}
\begin{aligned}
 H(X_C\mid S)
 &=H(X_C\mid S,Y_C)+kd+\sum_{v\in C}I(X_v;Y_v\mid Y_{F_v})\\
 &\quad+\sum_{v\in C}I(Y_v;X_{C-v}\mid S,X_v,Y_{F_v}).
\end{aligned}
\end{equation}
Comparison proves~\eqref{eq:core-bound}. At equality every mutual
information displayed in~\eqref{eq:core-tree} and~\eqref{eq:core-witness}
vanishes, and $H(X_C\mid S,Y_C)=0$. This holds for every root and
every admissible choice of the two orders.

We use the standard invariance of privacy under changes of the secret
prior, attributed to Blundo et al.~\cite{BDG} by Beimel and
Livne~\cite{BL}. Replace the law of $S$ by the uniform law on its support, keeping the
conditional law of all other variables given $S$ fixed. Recovery persists,
and each private tuple retains its law and is still private. In particular,
the left side of~\eqref{eq:core-bound} does not change. A strict increase
in $d$ would violate the bound. Thus the original secret was uniform.

\emph{Conditional laws.}
Write $p$ for probabilities, with the variable indicated by its lower-case
argument. All conditional probabilities below are evaluated at supported
conditioning values. Fix $D\subseteq C$, let $R=C\setminus D$, and
put the witnesses in $R$ first. For $v\in D$, at any supported joint outcome,
\begin{equation}\label{eq:core-bayes}
\begin{aligned}
 p(y_v\mid s,x_D,y_{F_v})
 &=p(y_v\mid s,x_v,y_{F_v})\\
 &=\frac{p(s\mid x_v,y_v,y_{F_v})}{p(s\mid x_v,y_{F_v})}
      p(y_v\mid x_v,y_{F_v})\\
 &=q\,p(y_v\mid y_{F_v}).
\end{aligned}
\end{equation}
The first line uses the last sum in~\eqref{eq:core-witness}.
The fraction is $q$ by recovery and privacy, and the other mutual
information in~\eqref{eq:core-witness} removes $x_v$ in the last line.
Multiplication over $D$ gives
$p(y_D\mid s,x_D,y_R)=q^{|D|}p(y_D\mid y_R)$.
Since $Y_C$ is private and $(S,Y_C)$ determines $X_D$, Bayes' formula yields
\begin{equation}\label{eq:core-fibers}
 p(x_D\mid s,y_R)
 =\frac{p(x_D\mid s,y_C)\,p(y_D\mid s,y_R)}
        {p(y_D\mid s,x_D,y_R)}=q^{-|D|}.
\end{equation}
Every supported $(s,x_D,y_R)$ has an extension to a supported joint
outcome. This proves the assertion about conditional supports. In
particular $p(x_C\mid s)=q^{-k}$ on support.

\emph{Separation.}
Two consequences of the vanishing terms will let us remove the
conditioning in~\eqref{eq:core-fibers}. First, for every $B\subseteq C$,
\begin{equation}\label{eq:core-markov}
 Y_B\indep X_{C\setminus B}\mid S,X_B .
\end{equation}
Indeed, put the witnesses in $B$ first. For $v\in B$, split
$X_{C-v}$ in the last sum of~\eqref{eq:core-witness} into $X_{B-v}$
followed by $X_{C\setminus B}$. The second term of this chain rule is
$I(Y_v;X_{C\setminus B}\mid S,X_B,Y_{F_v})=0$. Sum over $v\in B$.

Second, conditionally on $S$ the core law factors along $T$ from any
root, by~\eqref{eq:core-tree}:
\begin{equation}\label{eq:core-factor}
 p(x_C\mid s)=p(x_o)\prod_{v\ne o}p(x_v\mid s,x_{p(v)}).
\end{equation}
For fixed supported $s$, privacy ensures that each parent kernel is
defined at every supported parent symbol. Summing from the leaves
shows that the product has total mass one. Since it agrees with the
conditional law on its support, it is zero elsewhere.
In particular, the components of $T-u$ are conditionally independent
given $(S,X_u)$, by taking $o=u$. Suppose $A,B\subseteq C-u$ lie in
disjoint collections of these components. Then
\begin{equation}\label{eq:core-separate}
 X_A\indep Y_B\mid S,X_u .
\end{equation}
In fact, in the chain rule for $I(X_A;X_B,Y_B\mid S,X_u)$, the first
term vanishes by the tree factorization. The second vanishes
by~\eqref{eq:core-markov}, splitting off $X_u$ before $X_A$ on its
right-hand side. Thus the joint mutual information vanishes.

\emph{Uniform core marginals.}
For $k=1$ this follows from~\eqref{eq:core-fibers} and the privacy of
$X_C$. Otherwise delete an edge $uv$ and denote the resulting components
by $A\ni u$ and $B\ni v$. Let $n_A(x_u,s)$ count the possible values
of $X_{A-u}$ given $(x_u,s)$, counting the empty tuple once.
By~\eqref{eq:core-separate} this conditional law does not change upon
observing $Y_B$. By~\eqref{eq:core-fibers} with $D=A$ it is uniform:
fixing $x_u$ restricts a uniform law to a fiber. For any supported
$(x_u,y_B)$ the privacy of $(X_u,Y_B)$ gives, for \emph{every} $s\in\supp S$,
\[
 p(x_u\mid y_B)=p(x_u\mid s,y_B)=q^{-|A|}n_A(x_u,s).
\]
Consequently $n_A(x_u,s)$ depends only on $x_u$; write it as $n_A(x_u)$.
Likewise define $n_B(x_v)$.

Write $p_v$ for the marginal law of $X_v$. The endpoints of $uv$ are
independent by~\eqref{eq:core-tree}, and together they recover $S$.
Thus $p(x_u,x_v\mid s)=q\,p_u(x_u)p_v(x_v)$ on support. Factoring
the two sides of the edge in~\eqref{eq:core-factor} now gives
\begin{equation}\label{eq:core-cut-product}
 q^{-k}=p(x_C\mid s)
 =q\,\frac{p_u(x_u)}{n_A(x_u)}\,\frac{p_v(x_v)}{n_B(x_v)} .
\end{equation}
Unconditional independence ensures that \emph{every} pair of marginal
symbols $x_u,x_v$ extends to an outcome for some $s$. Neither factor
on the right depends on $s$. Hence each is constant on its marginal
support. In particular, on every supported branch outcome,
\[
\begin{aligned}
 p(x_B\mid s,x_u)
 &=p(x_v\mid s,x_u)\,p(x_{B-v}\mid s,x_v)\\
 &=q\,p_v(x_v)/n_B(x_v)
\end{aligned}
\]
is a constant depending only on the oriented edge. This applies in
both directions on every edge. Root at an arbitrary $w$ and multiply
these branch masses over the neighbors of $w$. By~\eqref{eq:core-factor},
$q^{-k}$ is $p_w(x_w)$ times their product. Thus $p_w$ is uniform.

Finally the individual bounds in the theorem force equality in the sum
and in each bound. Uniformity gives $m_v^k=q^{2k-1}$. Since
$\gcd(k,2k-1)=1$, comparison of prime exponents gives the stated powers.
\end{proof}

\subsection{The integer conditions on edge cuts}

For an edge $vu$ of $T$ let $D_{v,u}$ denote the component containing
$u$ after deletion of $vu$. Thus $D_{v,u}$ is the branch seen from $v$
in the direction of $u$. Write $T^+$ for the graph obtained from $T$
by adjoining one new leaf at each vertex, with $Y_v$ the share at the
leaf attached to $v$.

\begin{theorem}[Cut characterization]\label{thm:cuts}
Fix an integer $q\ge2$ and positive integers $(m_v)_{v\in C}$. Define
\[
 r_v=\frac{m_v}{q},\qquad b_D=\frac{q^{|D|}}{\prod_{i\in D}r_i}.
\]
The following are equivalent:
\begin{enumerate}
\item[\textup{(i)}] There are finite random variables satisfying~\eqref{eq:core-hyp} with equality
in~\eqref{eq:core-bound}, $|\supp S|=q$ and $|\supp X_v|=m_v$.
\item[\textup{(ii)}] The numbers $r_v$ are positive integers,
\begin{equation}\label{eq:core-integers}
 \prod_{v\in C}r_v=q^{k-1},\qquad
 b_D\in\N\quad\text{for each cut side } D.
\end{equation}
\item[\textup{(iii)}] A perfect scheme on $T^+$ realizes these supports with equality
in~\eqref{eq:core-bound}. It can be chosen with every $Y_v$ uniform
on $q$ symbols.
\end{enumerate}
For $k=1$ the conditions reduce to $m_v=q$.
\end{theorem}

\begin{proof}
Assume (i). Uniformity in Theorem~\ref{thm:core} turns the entropy
equality into $\prod_v m_v=q^{2k-1}$, giving the product in (ii).
For $k=1$ there is nothing more to prove in this direction. Otherwise
every vertex $i$ has a neighbor $j$. As in~\eqref{eq:core-cut-product},
edge independence and recovery give
\begin{equation}\label{eq:core-edge-mass}
 p(x_i\mid s,x_j)=q\,p_i(x_i)=1/r_i
 \qquad\text{on support}.
\end{equation}
Thus $r_i$ is the size of a conditional support, hence an integer.

Fix $D=D_{v,u}$ and put $R=C\setminus(D\cup\{v\})$. By rooting at
$v$ and multiplying~\eqref{eq:core-edge-mass} along the branch, the
law of $X_D$ given $(S,X_v)$ is uniform on $\prod_{i\in D}r_i$ points.
Its law is unchanged by conditioning further on $Y_R$,
by~\eqref{eq:core-separate}. Apply~\eqref{eq:core-fibers} to
$D\cup\{v\}$. Since $(X_v,Y_R)$ is private, we obtain on support
\[
 p(x_v\mid y_R)=p(x_v\mid s,y_R)
 =\frac{\prod_{i\in D}r_i}{q^{|D|+1}}=\frac1{q b_D}.
\]
It remains to divide this conditional support size by $q$. Order the
witnesses with $R$ first and $v$ next. Equation~\eqref{eq:core-witness}
gives $X_v\indep Y_v\mid Y_R$. Recovery by $(X_v,Y_v)$ and privacy of
$(Y_R,Y_v)$ now imply
\[
 p(x_v\mid s,y_R,y_v)
 =q\,p(x_v\mid y_R,y_v)=q\,p(x_v\mid y_R)=1/b_D
\]
on support. This proves integrality for every oriented edge.

Assume (ii). Since $D_{v,u}$ and $D_{u,v}$ partition $C$, while
the branches from $v$ partition $C-v$, the product condition gives
\begin{equation}\label{eq:core-edge-factors}
 b_{D_{v,u}}b_{D_{u,v}}=q,\qquad
 \prod_{u:\,vu\in E(T)} b_{D_{v,u}}=r_v .
\end{equation}
Write $q=\prod_p p^{e_p}$ and take the additive group
$G=\prod_{p\mid q}(\Z/p\Z)^{e_p}$. For each edge $vu$, partition its
copy of the coordinate index set of $G$ into two parts. Give $v$ a
part whose product of coordinate sizes is $b_{D_{v,u}}$, and give $u$
the complement. The first identity in~\eqref{eq:core-edge-factors}
permits this choice prime by prime, independently on each edge.
Let $\pi_{v,u}$ be projection onto the part given to $v$; an empty
part gives a constant projection.

Choose $S$ and $(M_v)_{v\in C}$ mutually independent and uniform in
$G$. Define
\[
 Y_v=S+M_v,\qquad
 X_v=\bigl(M_v,(\pi_{v,u}(Y_u))_{u:\,vu\in E(T)}\bigr).
\]
A leaf and its neighbor recover $S$ by subtraction. Across $vu$ the
two endpoints recover $\pi_{v,u}(S)$ and $\pi_{u,v}(S)$ by subtracting
the corresponding projections of $M_u$ and $M_v$. The two projections
together give $S$.

For privacy, group the observations of an independent set by the
index $i$ of the variable $M_i$ used. The set can see $M_i$ only at
vertex $i$. It can see functions of $S+M_i$ only at neighbors of $i$,
including its leaf. Thus each observed block consists either of $M_i$
or of a tuple of functions of $S+M_i$, never both. Given $S=s$ these
blocks are independent across $i$, and each block has a law independent
of $s$, even if several projections overlap. This proves privacy for
the entire set.

The entries of a fixed $X_v$ use distinct $M_i$ and hence are
independent and uniform given $S=s$, with a product law independent
of $s$. By~\eqref{eq:core-edge-factors} its support has size $qr_v=m_v$.
Each $Y_v$ is uniform on $G$, and the product condition gives equality
in~\eqref{eq:core-bound}. This proves (iii), which implies (i) by the
edges and independent sets of $T^+$.
\end{proof}

\begin{corollary}\label{cor:cut-count}
For fixed $q\ge2$, exactly $\tau(q)^{k-1}$ distinct labeled vectors
$(m_v)_{v\in C}$ occur at sum equality on $T^+$, where $\tau(q)$
denotes the number of positive divisors of $q$.
\end{corollary}
\begin{proof}
On each edge $vu$ choose positive integers $a_{v,u},a_{u,v}$ with
product $q$. There are $\tau(q)$ choices per edge. Set
$r_v=\prod_{u:\,vu\in E(T)}a_{v,u}$. Then $\prod_v r_v=q^{k-1}$.
For $D=D_{v,u}$, each internal edge contributes $q$ to
$\prod_{i\in D}r_i$ and the unique boundary edge contributes $a_{u,v}$.
Hence $\prod_{i\in D}r_i=q^{|D|-1}a_{u,v}$ and $b_D=a_{v,u}$.
Theorem~\ref{thm:cuts} gives existence. The same identity recovers
every edge choice from the vector, and~\eqref{eq:core-edge-factors}
shows that every admissible vector arises this way.
\end{proof}

For example, on a path of three core vertices with $q=6$, the vector
$(r_1,r_2,r_3)=(3,4,3)$ is admissible: the cut factors are $2$ on
the singleton sides and $3$ on the other sides. This gives unequal
core entropies at equality. The permutation $(4,3,3)$ has the same
product but fails the cut at the first vertex, since $6/4$ is not an
integer.

\subsection{Conditioning a subtree}
For the next lemma, reweight the secret to be uniform. Put $d=\ln q$,
$h_v=H(X_v)$ and $e=\sum_{v\in C}h_v-(2k-1)d$.

\begin{lemma}[Contraction]\label{lem:contract}
Let $K$ be a nonempty connected subtree of $T$. For each $u\in K$
let $R_u$ be the vertices outside $K$ whose path to $K$ first meets
$K$ at $u$, and put $W_u=Y_{R_u}$, $W=Y_{C\setminus K}$. Then
\[
 0\le \sum_{u\in K}H(X_u\mid W_u)-(2|K|-1)d\le e .
\]
\end{lemma}
\begin{proof}
Given any supported $W$, the variables on $K$ satisfy
\eqref{eq:core-hyp} with uniform secret. Apply the core bound and
average. Replacing $W$ by $W_u$ in its $u$th term only increases the
sum. For the other direction put $B_u=R_u\cup\{u\}$. The tree
expansion~\eqref{eq:core-tree} on $B_u$ gives
\[
 H(X_{B_u}\mid S)\le\sum_{x\in B_u}h_x-|R_u|d.
\]
Expanding one witness at a time as in~\eqref{eq:core-witness} gives
$I(X_{B_u};W_u\mid S)\ge |R_u|d$. The entropy left over is at least
$H(X_u\mid S,W_u)=H(X_u\mid W_u)$ by privacy. Sum over the partition
$(B_u)_{u\in K}$.
\end{proof}

We use a conditional version of the standard atom bound for private
recovering pairs~\cite[Theorem~1]{HCGU}; see also
Uduwerelle~\cite[p.~8, (1.6)]{Uduwerelle}. Yamamoto~\cite[Lemma~1,
p.~6]{Yamamoto} identifies the binary case as a special case of
Blundo, De Santis and Giorgio Gaggia~\cite[Lemma~3.2]{BDG}.
If $(A,Z)$ and $(B,Z)$ are private and
$(A,B,Z)$ recovers, then $p(a\mid z)\le1/q$. In fact, for fixed
$a,z$ the sets of $B$-values decoding to different secrets are disjoint.
Under the common law of $B$ given $z$ each has probability at least
$p(a\mid z)$, by conditioning on the corresponding secret and using
privacy of $(A,Z)$. This proves the bound. The bound alone does not
give the uniformity in Theorem~\ref{thm:core}: on the four-vertex path
with four possible secrets, each optimal middle share has eight
equiprobable values, of mass $1/8$ rather than $1/4$.

\subsection{Contraction with errors and leakage}
\begin{lemma}\label{lem:approx-contract}
Assume the recovery and privacy conditions of~\eqref{eq:core-hyp}
with the allowances in~\eqref{eq:defects}. At any $x\in C$ put
$W=Y_{C-x}$. Then
\begin{equation}\label{eq:acontract}
 H(X_x\mid W)\le\sum_{v\in C} H(X_v)-2(k-1)(d-L).
\end{equation}
\end{lemma}
\begin{proof}
For $k=1$ this is equality. Otherwise order the vertices starting
with an edge and add one vertex at a time next to a predecessor.
The first pair together with $S$ costs at most the sum of its two
entropies plus $f$ by Fano. Every further vertex costs at most
$H(X_v)-(d-L)$ given $S$ and earlier shares: its conditional mutual
information with $S$ given its parent is at least $d-\lambda-f$.
Thus
\[
 H(S,X_C)\le\sum_v H(X_v)+f-(k-2)(d-L).
\]
Exposing each $Y_v$ in $W$ lowers this joint entropy by at least
$d-L$: with $Z$ the preceding witnesses, the decrease dominates
$I(S;Y_v\mid X_v,Z)\ge d-L$ by privacy and Fano. Finally
$H(S,X_C\mid W)\ge H(X_x\mid W)+d-\lambda$. Combining these three
bounds gives~\eqref{eq:acontract}.
\end{proof}

\section{From a core to a whole forest}\label{sec:forests}

\begin{proof}[Proof of Theorem~\ref{thm:forest}]
\emph{Necessity.}
Choose any maximum core $C$ and an outside neighbor $y_v$ of each
$v\in C$. The induced graph on $C$ is a tree. The $y_v$ are distinct,
and no $y_v$ is adjacent to another $y_u$ or to a vertex in $C-v$:
any such incidence would close a cycle through the tree. Taking
$Y_v=X_{y_v}$ gives~\eqref{eq:core-hyp}. Thus
\[
 c\max_v H(X_v)\ \ge\ \sum_{v\in C}H(X_v)\ \ge\ (2c-1)H(S).
\]
At ratio $2-1/c$ both inequalities are tight. The last assertion of
Theorem~\ref{thm:core} gives the necessary powers for $S$ and all
the shares on $C$. Since the choice of $C$ was arbitrary, this
applies throughout the union of the maximum cores.

\emph{Edge multiplicities.}
We give the construction for every integer base, making explicit
the coordinate assignment in a star cover. We use the tree recurrence
of Csirmaz and Tardos~\cite[Section~IV]{CT} and the incoming and
outgoing counts of their packing lemma~\cite[Lemma~3.1]{CT}.
Give isolated vertices constant shares. Root every other component
and let $\ch(v)$ be the children of $v$. In the subtree below $v$,
including $v$, let $s_v$ be the largest size of a core containing
$v$, requiring each member to have at least one outside neighbor
in this subtree.
Set $s_v=0$ if no such core exists. This gives zero at leaves, and
otherwise
\begin{equation}\label{eq:recurrence}
 s_v=1+\sum_{u\in\ch(v)}s_u-\min_{u\in\ch(v)}s_u .
\end{equation}
Indeed at least one child must be left out to witness $v$; on any
included branch the parent of the child is in the set, so an
outside neighbor must come from within the branch. Omit a child of
minimum value and take maximizing cores in all positive remaining
branches. For a nonroot one can instead leave the parent outside
and use every positive branch. Hence
\begin{equation}\label{eq:parent}
 1+\sum_{u\in\ch(v)}s_u\le c\qquad(v\text{ not a root}).
\end{equation}
We use the \emph{same} $c$ even in components with smaller cores.

For an edge from parent $p$ to child $v$, prescribe incoming
multiplicities $d_{p,v}=s_v$ at $p$ and $d_{v,p}=c-s_v$ at $v$.
These are nonnegative and add to $c$. At every nonisolated vertex,
\begin{equation}\label{eq:load}
 \sum_{u\sim v}d_{v,u}-\min_{u\sim v}d_{v,u}\le c-1 .
\end{equation}
To see this, omit any one term. Omitting the parent term
gives~\eqref{eq:parent}. Omitting a child term gives a sum of the
other children's values at most $s_v-1$ by~\eqref{eq:recurrence}.
Add $c-s_v$ at a nonroot; at a root use $s_v\le c$.

\emph{Assigning the coordinates.}
Take $S$ uniform in $(\Z/t\Z)^c$, $t\ge2$. Fix a bipartition of each
component into black and white vertices. For each edge, the black
vertex receives a prefix of the $c$ coordinates of its prescribed
length, and the white vertex receives the complementary suffix.
A vertex sends exactly those coordinates its neighbor receives.
At any one vertex all outgoing sets are nested, because its color
is fixed for the whole tree. Their union has size
$c-\min_{u\sim v}d_{v,u}$.

For every pair $(v,j)$ for which $v$ sends coordinate $j$, choose
a fresh uniform symbol $R_{v,j}$ in $\Z/t\Z$, all independent of one
another and of $S$. Put $R_{v,j}$ in $v$'s share and the \emph{same}
symbol $S_j-R_{v,j}$ in the share of every intended recipient.
Each edge recovers every coordinate by addition. An independent
set sees, for each mask, either that mask or copies of its translate,
never both. Conditional on any secret, the blocks belonging to distinct
masks are independent, and the law of each block is independent of
the secret. This proves privacy, including for independent sets
meeting several components. At a nonisolated vertex the number of
symbols stored is
\[
  c-\min_{u\sim v}d_{v,u}+\sum_{u\sim v}d_{v,u}\le 2c-1
\]
by~\eqref{eq:load}. The ratio is at most $(2c-1)/c$, so the lower
bound is attained. This proves both sufficiency and the stated
support ceiling.
\end{proof}

\begin{corollary}[A common capacity]\label{cor:capacity}
For fixed integers $q\ge2$ and $M\ge1$, the optimal forest ratio
is attained with secret support $q$ and every share supported on at
most $M$ symbols if and only if $q=t^c$ and $M\ge t^{2c-1}$ for an
integer $t\ge2$.
\end{corollary}
\begin{proof}
A maximum core supplies the necessary share size. The coordinate
construction meets that size bound simultaneously at all vertices.
\end{proof}

\begin{corollary}[Replacing vertices by independent sets]\label{cor:twins}
Replace each vertex of the forest by a nonempty finite independent
class, joining two classes completely when their original vertices
are adjacent and adding no other edges. The new graph has the same
optimal ratio and support spectrum, with the same criterion in
Corollary~\ref{cor:capacity}.
\end{corollary}
\begin{proof}
Restrict to one representative of each class in one direction.
In the other, give all members of a class the original share.
An independent set projects to an independent set, and repetition
does not change the information in a tuple. Both operations preserve
the secret and cannot increase the largest share entropy or support.
\end{proof}

\section{Simultaneous tree substitutions}\label{sec:substitutions}
We prove the ratio and prime-power assertions of
Theorem~\ref{thm:classification}. We give the finite-attainment
argument at the optimum for all sizes in Section~\ref{sec:attain}.

\subsection{What restriction to a transversal preserves}
Choose one vertex from each module. These vertices and the witnesses
induce $T$ with one leaf adjoined at each vertex. The core sum bound
gives $\rho\ge\alpha$. For $c\ge2$ Theorem~\ref{thm:gap} below applies to this
induced subgraph. Thus $\sigma_q(G)=\alpha$ requires $q=t^c$
even before attainment is known. For $c=1$ the condition is automatic.

For the remaining lower bounds, uniformize $S$ as in
Section~\ref{sec:core}, and put $d=\ln q$ and
$\varepsilon=\rho-\alpha$ for the resulting scheme.
Write $Y_i=X_{y_i}$ and $W_i=(Y_j:j\ne i)$. A transversal can be
chosen through any vertex $x\in H_i$. In Lemma~\ref{lem:contract}
use the singleton subtree containing $x$. The whole-core sum excess
is at most $c\varepsilon d$, so
\begin{equation}\label{eq:module-contraction}
 d\le H(X_x\mid W_i)\le (1+c\varepsilon)d.
\end{equation}

If $H_i$ is not complete multipartite, nonadjacency (including
equality) is not transitive. Thus there is an edge $xb$ and a vertex
$w$ adjacent to neither endpoint. Put $W=W_i$, $U=Y_i$, $A=X_x$,
$B=X_b$ and $V=X_w$. Joint privacy of $(W,B,V)$ and recovery at $xb$
give $H(A\mid W,V)\ge I(S;A\mid W,V,B)=d$, hence $I(A;V\mid W)\le c\varepsilon d$.
Joint privacy of $(W,U)$ and $(W,A,V)$, and recovery from $(U,A)$
and $(U,V)$, give the identity
\begin{align*}
 &H(U\mid W)+I(A;V\mid W)-2d\\
 &\quad=I(U;A\mid W)+I(U;V\mid W)\\
 &\qquad +I(A;V\mid S,U,W)+H(U\mid S,A,V,W).
\end{align*}
To check the identity expand $I(U;A,V\mid S,W)$ by inclusion and
exclusion, applying~\eqref{eq:core-shift} to the two pairs.
The right side is nonnegative. Using $H(U\mid W)\le\rho d$ gives
$\rho+c\varepsilon\ge 2$ and therefore $\rho\ge 2-1/(c+1)$.
Uniformization does not increase the objective, so this bound holds
for the original scheme as well.

For a module with $k$ parts, take one representative of each part
together with its witness. They form a clique. Draw $W=W_i$ and
independently sample two full share tuples under two distinct secrets
and the same value of $W$. Recovery permits agreement on at most
one clique column. For each clique share $V$, privacy of $(W,V)$ makes
its conditional agreement probability $\sum_v p_V(v\mid W)^2$.
Jensen's inequality gives an unconditional agreement probability
at least $\exp(-H(V\mid W))$. This is the conditional version of the
Kilian--Nisan counting argument~\cite{CCX}, \cite[p.~3:2]{Bogdanov}.
For the extension to nonzero defects, see
Theorem~\ref{prop:noisy-clique}. By
\eqref{eq:module-contraction},
\[
 1\ge k q^{-1-c\varepsilon}+q^{-\alpha-\varepsilon}
 \ge q^{-c\varepsilon}(k/q+q^{-\alpha}).
\]
Taking infima yields
\begin{equation}\label{eq:parts-gap}
 \sigma_q(G)-\alpha\ge
  \frac{\max\{0,\ln(k/q+q^{-\alpha})\}}{c\ln q}.
\end{equation}
The witness column makes the bound strict even at $k=q$.

\subsection{Simultaneous construction at the sharp threshold}
Suppose all modules are complete multipartite and $q=t^c>k$ is a
prime power. Then $t$ is a prime power. Use the field $K=\F_q$ as a
$c$-dimensional space over $\F_t$. For each edge $ij$ let $D_{ij}$ be
the component containing $j$ after deleting $ij$. Choose complementary
coordinate projections $\pi_{ij},\pi_{ji}$ of ranks $|D_{ij}|$ and
$|D_{ji}|$. Within each module label the parts by distinct nonzero
$\lambda\in K$. Draw $S,Y_1,\ldots,Y_c$ independently and uniformly
in $K$. Give witness $y_i$ the share $Y_i$ and each vertex of the part
labeled $\lambda$ in $H_i$ the share
\begin{equation}\label{eq:simultaneous}
 X_{i,\lambda}
 =\bigl(Y_i+\lambda S,\ (\pi_{ij}(\lambda Y_j))_{j\sim i}\bigr).
\end{equation}

Witness edges and edges within a module recover by subtraction and
division by a nonzero coefficient. Across $ij$, the parts with labels
$\lambda,\mu$ recover the two complementary projections of
$\lambda\mu S$. Indeed,
\[
 \pi_{ij}\bigl(\lambda(Y_j+\mu S)\bigr)-\pi_{ij}(\lambda Y_j)
   =\pi_{ij}(\lambda\mu S).
\]
The first term uses the share at $j$ and the second the share at $i$.
Interchanging the endpoints gives the complementary projection.

If an independent set meets modules indexed by $I$, then $I$ is
independent in $T$, at most one part is used per module, and $y_i$
is excluded for $i\in I$. Its view is a function of
$((Y_i+\lambda_i S)_{i\in I},(Y_j)_{j\notin I})$, whose conditional
law is the same for every secret. This proves joint privacy. For
each $i$, the branches $D_{ij}$ partition $V(T)\setminus\{i\}$.
Conditional on $S$, the entries in \eqref{eq:simultaneous} are
independent and uniform on their coordinate spaces, by independence
of the masks and nonzero scalar multiplication. Their conditional
law is also the same for every $S$. Thus the module-share entropy
is $(2c-1)\ln t$, while a witness has entropy $c\ln t$.
The resulting ratio is $\alpha$. Arbitrarily large prime powers now
give the unrestricted optimum. With the lower bounds this proves
the prime-power classification. Applying it to $q=p^{an}$ gives
Corollary~\ref{cor:length}, since $q$ is a $c$th power exactly when
$c\mid an$.

\section{A quantitative obstruction from orthogonal arrays}\label{sec:arrays}

The power and part-count tests do not settle the composite case.
We first give a local result that does not refer to a tree. An
$\OA(q^2,r+1,q,2)$ is an array with $q^2$ rows and $r+1$ columns
on $q$ symbols such that each ordered pair occurs exactly once in
any two distinct columns. The extra column below is the secret.

\subsection{A local rounding theorem}
Let $S$ be uniform on $q\ge2$ symbols. Take $r\ge2$ observations
$A_1,\ldots,A_r$ and a common observation $W$. Suppose that for all
$i$ and all distinct pairs $i,j$,
\begin{equation}\label{eq:local-model}
 I(S;W,A_i)\le\lambda,\qquad
 \Pr\{g_{ij}(W,A_i,A_j)\ne S\}\le\eta
\end{equation}
for some decoders, one per unordered pair. Put
\[
 D=\frac1r\sum_i H(A_i\mid W)-\ln q,\qquad
 \delta=\sqrt{\lambda/2},\qquad b=\delta+\eta .
\]
Here and below $\lambda$ is in nats. In particular a zero leakage
bound means joint privacy with $W$, not just privacy of $A_i$.

\begin{theorem}[Conditional array bound]\label{thm:round}
If there is no $\OA(q^2,r+1,q,2)$, then
\begin{equation}\label{eq:tradeoff}
 \frac{1}{rq}\le 1-\exp(-D-q b)+(q-1)b+q\delta+
                      \frac{q(r-1)}{2}\eta .
\end{equation}
In particular, at zero error and leakage,
\begin{equation}\label{eq:round-perfect}
 D\ge B_{r,q}:=-\ln\bigl(1-1/(rq)\bigr)>1/(rq).
\end{equation}
Neither bound depends on the size of an observation alphabet.
\end{theorem}

\begin{proof}
Fix a supported value $w$ of $W$ and work with its conditional law,
which need not have a uniform secret. Let $p_i$ be the marginal of
$A_i$ in this law. Write $e_{ij}$ for the conditional error and
\[
 \Delta_i=\|P_{S,A_i\mid w}-U_{[q]}\times p_i\|_{\rm TV},\qquad
 \gamma_i=\Delta_{j(i)}+e_{i,j(i)},
\]
where $j(i)$ follows $i$ cyclically and $[q]=\{1,\ldots,q\}$.
Relabel the secrets by $[q]$. For fixed $a$, the event
$S=g_{ij}(w,a,A_j)$ has probability $1/q$ under
$U_{[q]}\times p_j$. Under the true conditional law it contains
$\{A_i=a\}$ except for decoding errors. Taking $j=j(i)$ gives
\begin{equation}\label{eq:cap-approx}
 p_i(a)\le 1/q+\gamma_i.
\end{equation}

\emph{Retain by rank.} Let $R_i$ consist of the $q$ most probable
symbols of column $i$, breaking ties arbitrarily and padding by zeros
if needed. Write $L_i=1-p_i(R_i)$ and $m_i=\min_{a\in R_i}p_i(a)$.
With $u_i=1/q+\gamma_i$, the lost mass satisfies
\begin{align*}
 \sum_{a\notin R_i}p_i(a)^2&\le m_i L_i,\\
 \sum_{a\in R_i}p_i(a)(u_i-p_i(a))
 &\ge m_i(q u_i-1+L_i)\ge m_i L_i .
\end{align*}
Hence $\sum_a p_i(a)^2\le u_i(1-L_i)$. By Jensen's inequality,
$\exp(-H(p_i))\le\sum_a p_i(a)^2$. With $D_i=H(p_i)-\ln q$,
\begin{equation}\label{eq:rank-trim}
 L_i\le 1-\frac{\exp(-D_i)}{1+q\gamma_i}
       \le 1-\exp(-D_i-q\gamma_i).
\end{equation}

\emph{Certify all rows at once.} Keep outcomes for which every
$A_i\in R_i$ and every pair decoder is correct. We claim that
these outcomes realize each $(s,a)\in[q]\times R_i$ in columns
$(S,A_i)$, for every $i$, whenever
\begin{equation}\label{eq:survive}
 \sum_j L_j+(q-1)\max_j\gamma_j+q\sum_j\Delta_j
       +q\sum_{j<l} e_{jl}<1/q .
\end{equation}
Indeed, the probability of $(s,a)$ before the deletion is at least
$p_i(a)/q-\Delta_i$. The deletions from this event have probability
at most
\[
 \sum_{j\ne i}(L_j/q+\Delta_j)+\sum_{j<l}e_{jl} .
\]
There is no loss from column $i$ itself. By~\eqref{eq:cap-approx},
$p_i(a)\ge 1/q-L_i-(q-1)\gamma_i$. Substitution proves the claim.

For two representative columns $i,j$, at least $q$ pairs occur
for each secret, and sets of pairs for distinct secrets are disjoint
by correct decoding. Only $q^2$ pairs are available. Thus, at each
secret, the pairs form a bijection between the retained alphabets.
The secret and the first retained column determine all others, so
we obtain exactly $q^2$ distinct rows. Their projections give the
required array, including the pairs involving $S$.

If there is no array, \eqref{eq:survive} fails at every supported $w$.
Average its reverse over $W$ and divide by $r$. We have
$\mathbb E\Delta_i\le\delta$ by Pinsker's inequality applied to
$P_{S,W,A_i}$ and $U_{[q]}\times P_{W,A_i}$, whence
$\mathbb E\gamma_i\le b$. Bound the maximum by the sum, and apply
concavity of $1-\exp(-x)$ in~\eqref{eq:rank-trim} over both $w$ and
$i$. This gives~\eqref{eq:tradeoff}. Setting $\lambda=\eta=0$ proves
\eqref{eq:round-perfect}.
\end{proof}

\subsection{Application to substitutions}
Use the approximate model~\eqref{eq:defects}; $\rho$ need not be at
least $\alpha$. By Lemma~\ref{lem:approx-contract} on a transversal,
each representative satisfies $H(X_x\mid W_i)\le d+A$, where
\begin{equation}\label{eq:slack-approx}
 A=c(\rho-\alpha)d+2(c-1)L .
\end{equation}

\begin{corollary}[Design gap with errors]\label{cor:design}
For the substitutions of Theorem~\ref{thm:classification} with
complete multipartite modules, set
$r=k$ if $c\ge2$ and $r=k+1$ if $c=1$. If the array in
Theorem~\ref{thm:round} does not exist, \eqref{eq:tradeoff} holds
with $D$ replaced by $A$.
In particular, for perfect schemes,
\begin{equation}\label{eq:oa-gap}
 \boxed{\displaystyle \sigma_q(G)\ge\alpha+
         \frac{B_{r,q}}{c\ln q}.}
\end{equation}
\end{corollary}

\begin{proof}
For $c=1$ use the representatives and witness with $W$ constant.
Each entropy is at most $\rho d=d+A$. Otherwise take the $k$
representatives and $W=W_i$. For $k=1$ the two-column array exists.
In all other cases~\eqref{eq:local-model} holds by graph privacy and
recovery with defects. The right side of~\eqref{eq:tradeoff} is
increasing in $D$, which is at most $A$ by the preceding bounds.
For perfect schemes one can first uniformize the prior, so the
result applies to the infimum over all secret laws of support $q$.
\end{proof}

The proof in~\cite{TreePreprint} kept only masses above $1/(q+1)$.
For $c\ge2$ the resulting numerator in~\eqref{eq:oa-gap} was
$\ln(1+1/q)/((q+1)k)$. Since $B_{k,q}>1/(kq)$ and
$\ln(1+1/q)<1/q$, the new lower bound on the excess is more than
$q+1$ times the earlier one. This compares guaranteed lower bounds,
not the optimal excess itself.

\subsection{Clique collisions with errors and leakage}
The conditional collision argument for~\eqref{eq:parts-gap} also
admits a quantitative version. Here it is useful to sample the
secrets as part of the observations, rather than to fix two distinct
secrets in advance.

\begin{theorem}[Conditional clique bound]\label{prop:noisy-clique}
In~\eqref{eq:local-model}, write $m$ for the number of observations
and $a=1-1/q$. Then
\begin{equation}\label{eq:noisy-clique}
 \sum_{i=1}^m \exp\{-H(A_i\mid W)\}
 \le 1+\frac{(m-1)\lambda+\binom m2(2\eta-\eta^2)}{a}.
\end{equation}
\end{theorem}
\begin{proof}
Given $W$, draw two independent copies of $(S,A_1,\ldots,A_m)$.
Let $D=\{S\ne S'\}$ and $M_i=\{A_i=A_i'\}$. If $D,M_i,M_j$
all occur, at least one copy is decoded incorrectly by $g_{ij}$.
Given $W$, the two error events are independent with the same
conditional probability $e_{ij}(W)$. Thus
\[
 \Pr(D\cap M_i\cap M_j)\le
 \mathbb E[2e_{ij}(W)-e_{ij}(W)^2]\le2\eta-\eta^2.
\]
Since $h\le1+\binom h2$ for every integer $h\ge0$, counting matches
gives
\begin{equation}\label{eq:noisy-match}
 \sum_i\Pr(D\cap M_i)\le\Pr(D)+\binom m2(2\eta-\eta^2).
\end{equation}

Write $u=U_{[q]}$, $R=P_{S\mid W}-u$ and
$R_i=P_{S\mid W,A_i}-u$, viewing these as random vectors.
Put $p_i(v)=\Pr(A_i=v\mid W)$. Then
\[
 \Pr(D)=a-\mathbb E\|R\|_2^2,\qquad
 \Pr(D\cap M_i)=a\mathbb E\sum_v p_i(v)^2-L_i,
\]
where $L_i=\mathbb E[\mathbf1_{M_i}\|R_i\|_2^2]$.
By Jensen's inequality $\mathbb E\sum_v p_i(v)^2\ge
\exp\{-H(A_i\mid W)\}$. On $M_i$, the two posterior vectors agree,
so conditional independence and $\mathbb E[R_i\mid W]=R$ give
\[
 4L_i\le\mathbb E\|R_i+R_i'\|_2^2
 =2\mathbb E\|R_i\|_2^2+2\mathbb E\|R\|_2^2.
\]
For a probability vector $p$, the positive and negative parts of
$p-u$ each have mass $\|p-u\|_{\rm TV}$. Hence
$\|p-u\|_2^2\le2\|p-u\|_{\rm TV}^2\le D_{\rm KL}(p\|u)$
by Pinsker's inequality. Averaging and using uniformity of $S$ gives
\begin{align*}
 \sum_i L_i-\mathbb E\|R\|_2^2
 &\le \tfrac12\sum_i I(S;W,A_i)+\tfrac{m-2}{2}I(S;W)\\
 &\le(m-1)\lambda.
\end{align*}
Substituting in~\eqref{eq:noisy-match} proves the claim.
\end{proof}

In a witnessed substitution, take one representative from each of
$k$ parts of a module $H_i$, together with its witness $Y_i$.
These $m=k+1$ shares form a clique. With $W=W_i$, each single share
and $W$ form an independent-set view. Lemma~\ref{lem:approx-contract} bounds each representative's conditional
entropy by $d+A$, where $A$ is given by~\eqref{eq:slack-approx};
for $c=1$ this is just $\rho d$. The witness has conditional entropy
at most $\rho d$. Thus
\begin{equation}\label{eq:noisy-parts}
 \frac{k}{q}e^{-A}+q^{-\rho}\le
 1+\frac{k\lambda+\binom{k+1}{2}(2\eta-\eta^2)}{1-1/q}.
\end{equation}

For $G_4$ in Example~\ref{ex:matched}, let $q=k=4$ and $c=2$.
With $x=4^{-(\rho-3/2)}$, $a_0=\exp\{-2(\lambda+f)\}$ and
$R=1+(4\lambda+20\eta-10\eta^2)/(3/4)$,
\eqref{eq:noisy-parts} reads $a_0 x^2+x/8\le R$. Consequently
\[
 \rho\ge \frac32+
 \frac{1}{\ln4}\ln\frac{1+\sqrt{1+256a_0 R}}{16R}.
\]
In particular, $\rho>1.52622$ at $\lambda=\eta=10^{-3}$.
With perfect recovery and privacy the lower bound becomes
$3/2+\ln((1+\sqrt{257})/16)/\ln4>1.54505$.

\begin{example}[Six secrets on a triangle]\label{ex:six}
A triangle is the one-module case with $k=2$. An
$\OA(36,4,6,2)$ would give two orthogonal Latin squares of order six
by indexing the rows with its first two columns. No such pair
exists, by Tarry's theorem; see also Stinson~\cite{Stinson}.
The six-symbol ideal case also falls under the small-domain
classification of Beimel et al.~\cite{BBFM}. Here the issue is a
positive entropy gap even without a share-alphabet cap:
\[
 1+\frac{\ln(18/17)}{\ln 6}\le\sigma_6(K_3)\le\frac{\ln 7}{\ln 6}.
\]
For the upper bound restrict the seven-symbol field scheme to six
secrets. Both numerical tests $q=t^c$ and $q>k$ hold here.
The lower bound uses the witness as a third share column, which is
justified by $c=1$. For a uniform secret with perfect privacy but
edge error at most $10^{-3}$, put $r=3$, $q=6$ and $\lambda=0$
in~\eqref{eq:tradeoff}. Even with this allowance,
\[
 \rho\ge 1+\frac{-\ln(17/18+11/1000)-6/1000}{\ln6}>1.022.
\]
\end{example}

\subsection{Composite secret sizes}
The one-module case $c=1$ reduces to the classical criterion
asking for a strength-two array with $k+2$ columns
\cite[Theorem~21]{JM}, \cite[Lemma~10]{PZ},
because the witness is then itself one more part. Indeed, at
ratio one a qualified pair of representative shares $U,V$ satisfies
$\ln q\le H(U\mid V)=\ln q+H(U\mid S,V)\le H(U)\le\ln q$.
Thus $U$ is independent of $V$ and is a function of $(S,V)$.
For fixed $V$, recovery makes $U$ uniform on $q$ labels. The
secret and any representative can index the $q^2$ rows, and
all pairs of columns are orthogonal. Conversely, a uniformly
sampled array row gives an optimal scheme: take one column as
secret, one for the witness, and repeat each part's column on all
vertices of the part. If the array is missing, Corollary~\ref{cor:design}
gives a strict gap, so the criterion also applies to the infimum.

For larger $c$, suppose the necessary array in
Corollary~\ref{cor:design} exists and $q>k$. Taking the rows as
points and the $q$ fibers in each column as a parallel class gives a
net of deficiency $D=q+1-(k+1)=q-k$. Bruck's completion
theorem~\cite[Theorem~4.3 and Corollary]{Bruck} completes this net
to an affine plane of order $q$ whenever $q>P(D-1)$, with
$P(x)=x^4/2+x^3+x^2+3x/2$. For example, take odd $c\ge3$,
$q=21^c$, and $k=q-1$. Then $D=1$ and both numerical conditions
$q=t^c>k$ hold. An affine plane would extend to a projective plane.
But $q\equiv1\pmod4$ and its square-free part $21$ contains the
prime $3\equiv3\pmod4$, contrary to Bruck--Ryser~\cite[Theorem~1]{BruckRyser}. Thus \eqref{eq:oa-gap}
excludes this family of sizes.

For fixed $k$, all sufficiently large orders $t$ have $k$
mutually orthogonal Latin squares~\cite{CES}. Use them coordinatewise
on vectors of length $c$: replace the first entry in
\eqref{eq:simultaneous} by $L_\lambda(S,Y_i)$ and use projections
of $Y_j$ without multiplication for the remaining entries.
In one module two different square outputs determine both inputs.
Across a tree edge, the projected mask and the corresponding
coordinates of the other endpoint's first entry determine the
secret's coordinates on that side. The same privacy and entropy
arguments apply. Thus for a fixed substitution all sufficiently
large $c$th powers are attainable.

If $k\le 2^c-1$, the spectrum is exactly $\{t^c:t\ge2\}$.
Factor an integer $t$ into its maximal prime-power factors $u$.
For each factor, $u^c\ge2^c>k$, and taking the independent product
of the field schemes preserves recovery, privacy and the entropy
ratio. The arithmetic gap excludes all other sizes.

\subsection{A global compatibility test for composite orders}
For specified alphabets one can enumerate supports and impose
privacy by linear programming; see the discussion of Applebaum and
Nir~\cite{AN} in~\cite[p.~3]{Yamamoto}. Our task is to bound the
alphabets under an entropy cap and couple the lines across modules. We give a
necessary and sufficient test with finite combinatorial data and a
bounded number of real parameters. This is not a numerical
classification by the prime factors of $q$.

Keep one representative per part, writing $k_i$ for the part count
at $i$. Restriction and copying back preserve feasibility. Suppose
$q=t^c$, $M=t^{2c-1}$ and $R=M/q$. At witness $i$ take an alphabet
of distinct tables $y_i=(y_{ia}:[M]\to[q])_{a=1}^{k_i}$ with each
output having $R$ preimages in each column. Thus the alphabet has at
most $(M!/(R!)^q)^{k_i}$ entries. Choose a nonempty set $\Omega$ of
rows $y=(y_i)_i$ and labels $F_{ia}(s,y)\in[M]$ for each secret $s$
and row. Impose the following tests.
\begin{enumerate}
\item $y_{ia}(F_{ia}(s,y))=s$. For adjacent representatives the
pair of labels never occurs under two secrets, even across rows.
\item For fixed $y_{-i}=w$ on a nonempty line, the labels at $ia$
over that line and all secrets form a set $L_{ia}(w)$ of size $q$.
\item For $I$ independent in $T$, one part $a_i$ per $i\in I$ and
fixed $y_{-I}=w$, the tuples $(F_{ia_i}(s,y))_{i\in I}$ across the
fiber and \emph{all secrets together} number at most $q^{|I|}$.
\end{enumerate}
Let $P$ be the rational polytope of probability weights $p_y$ on
$\Omega$ satisfying on each line, for each part $a$, secret $s$ and $x\in L_{ia}(w)$,
\begin{equation}\label{eq:lines}
 q\sum_{y:y_{-i}=w,\ F_{ia}(s,y)=x} p_y
 =\sum_{y:y_{-i}=w}p_y .
\end{equation}

\begin{theorem}[Compatible witness tables]\label{thm:tables}
The size $q$ is optimal if and only if such data exist with a mixture
of at most $c$ vertices of $P$ whose witness marginals all have
entropy at most $\ln M$. If all but at most one witness must have
support at most $M$, one vertex suffices, with the corresponding
alphabet caps imposed in the test.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:classification} take a finite optimal scheme.
Each representative is uniform on $M$ labels by Theorem~\ref{thm:core}
on a transversal. Ordering its witness first in~\eqref{eq:core-witness}
gives independence from that witness. Consequently the decoder tables
are balanced, since the secret is uniform given the witness. Merge
identical tables. Apply the equality argument again: conditional on
$S,Y$ every representative is deterministic, yielding the $F_{ia}$.
All witnesses together are private. On each line,~\eqref{eq:core-fibers}
with a singleton and joint privacy give test 2 and~\eqref{eq:lines}.
Applying the same identity to $I$ in a transversal through the chosen
parts gives test 3 by privacy.

Conversely sample a row with the given weights independently of $S$.
Test 1 gives recovery. The line equations give privacy of each
representative jointly with every other module's witness taken
together. This suffices for~\eqref{eq:core-hyp} on each transversal.
The cap $\ln M$ on its labels forces sum equality. For each supported
$w=y_{-I}$,~\eqref{eq:core-fibers} now gives, at each secret, a uniform
law on $q^{|I|}$ tuples. Test 3 forces the supports to coincide, even
if some row weights are zero. These views contain every independent
view after allowing copies within parts. This proves sufficiency.

It remains to reduce the weights. At a feasible point in the relative
interior of a face of dimension at least $c$, choose a nonzero tangent
direction annihilating the derivatives of the first $c-1$ marginal
entropies. Choose the sign so the last derivative is nonpositive.
Zero marginal coordinates vanish throughout this face. Concavity
and continuity imply no entropy increases along the ray up to the
boundary. Repeat and apply Carath\'eodory's theorem on the final face
of dimension at most $c-1$. With all but one alphabet capped, minimize
the sole remaining concave entropy at a vertex.
\end{proof}

Under this last restriction the test is discrete: for rational
probabilities $n_j/D$, the entropy check is exactly
$D^D\le M^D\prod_{n_j>0}n_j^{n_j}$. Without it the test still allows
real mixture coefficients. On each positive line there is also a necessary
condition on its particular array. The secret and the representatives
form a uniform array by the pair count in Theorem~\ref{thm:round}.
Each witness value selects a transversal, meaning $q$ rows using
each symbol once in each column, by varying $s$. Giving that
transversal weight $qP(Y_i=y_i\mid Y_{-i}=w)$ covers each row with
total weight one. For even $q$ the array $(s,x,s+x\bmod q)$ cannot
occur on such a line. This is the classical cyclic obstruction
\cite[p.~171]{Wanless}: summing each column on a transversal would
force $q/2\equiv0\pmod q$. This excludes a specified array, not the
order $q$.

\section{Stability on a core}\label{sec:stability}

Assume~\eqref{eq:core-hyp} for finite random variables with
$H(S)>0$ and $q=|\supp S|\ge2$. Put
\[
 d=\log q,\qquad \alpha=2-1/k,\qquad M=q^\alpha .
\]
Suppose $h_v=H(X_v)\le(\alpha+\varepsilon)H(S)$ for all $v\in C$
and put $\tau=k\varepsilon d$. As before, reweight $S$ to be uniform
on its support. Write $P_S^0$ for its old law. All probabilities and
expectations below refer to the new law. The individual share laws
are unchanged. The following exact accounting identity gives the
first stability estimate:
\begin{align}
 e&=\sum_{v\in C}h_v-(2k-1)d\ge0,\nonumber\\
 \tau&=e+k(\alpha+\varepsilon)D(P_S^0\Vert U_{\supp S})\nonumber\\
   &\quad+\sum_{v\in C}\bigl((\alpha+\varepsilon)H(P_S^0)-h_v\bigr).
 \label{eq:prior-account}
\end{align}
Indeed the divergence equals $d-H(P_S^0)$. Thus
\begin{equation}\label{eq:prior}
 D(P_S^0\Vert U_{\supp S})\le\frac{\varepsilon d}{\alpha+\varepsilon},
 \qquad e-(k-1)\varepsilon d\le h_v-\alpha d\le\varepsilon d .
\end{equation}

\subsection{Simultaneous marginal estimates}

A small entropy excess does not bound the actual number of symbols.
Append independent noise with mass $1-p$ at one symbol and mass $p/N$
at each of $N$ others. Its entropy is $H_{\rm bin}(p)+p\log N$,
which can tend to zero as $N\to\infty$, while the enlarged marginal
has distance at least $1-p-1/(N+1)$ from uniform on its full support.
We therefore select a subset of symbols.

\begin{theorem}\label{thm:stability}
For $v\in C$ let $m$ be its degree in $T$ and set
\[
 K_m=\left(2\sqrt{2(5m+3)}+m^2d/\sqrt2\right)^2,\qquad
 \nu_v=(K_m+1)\tau .
\]
Let $A_v=\{x:p_v(x)\ge1/(\exp(1)M)\}$, where $p_v$ is the law of $X_v$.
Then simultaneously for all $v$
\begin{align}
 \Pr(X_v\notin A_v)&\le2\nu_v,\qquad
 \left||A_v|/M-1\right|\le\tau+4\nu_v,\label{eq:trim}\\
 \|p_v-U_{A_v}\|_{\rm TV}
 &\le\tfrac12(\sqrt{6\nu_v}+\tau+4\nu_v)
 \quad\text{if } A_v\ne\varnothing .\label{eq:tv}
\end{align}
In particular $2\nu_v<1$ guarantees nonemptiness.
\end{theorem}

See Appendix~\ref{app:stability} for the proof.

\subsection{A joint law at near equality}
Let $\ell_0(a)=a/\ln(1/a)$ near zero, with $\ell_0(0)=0$. We now
allow defects and assume only a cap on the \emph{sum} of entropies.
The conclusion concerns the core and witness decoder tables, not
extraneous information in the original witnesses.

\begin{theorem}[Joint stability]\label{thm:joint}
Fix $k,q$ and allow the defects in~\eqref{eq:defects} for the core
conditions~\eqref{eq:core-hyp}. Suppose
$\sum_v H(X_v)\le(2k-1+\varepsilon)d$ with $\varepsilon\ge0$. As $\varepsilon+\eta+\lambda\to0$, there are
leading sets $A_v$ of the most probable labels such that
\begin{equation}\label{eq:joint-tail}
 \Pr\{\exists v:X_v\notin A_v\}
 =O_{k,q}\bigl(\ell_0(\varepsilon+\lambda+\eta^2)\bigr).
\end{equation}
At each vertex replace $Y_v$ by its decoder table on $A_v$. The
resulting joint law $P^*$ of the secret, core and tables dominates
$(1-r)Q$ pointwise, where $Q$ satisfies~\eqref{eq:core-hyp} exactly
at sum equality with the same decoders, and
\[
 r=O_{k,q}\bigl(\ell_0(\varepsilon)+\sqrt\lambda+\eta\bigr).
\]
In particular the total variation distance is at most $r$. The
sizes $|A_v|$ satisfy Theorem~\ref{thm:cuts}. At each secret $s$,
$Q$ is uniform on the $q^k$ core tuples in $\prod_v A_v$ satisfying
all tree-edge decoders at $s$.
\end{theorem}

\begin{proof}
Set $n=q^k$. We first prove concentration of the conditional
surprisal $-\ln p(X_C\mid S)$ at $kd$, uniformly in the alphabets.
Write $F$ for the preceding witnesses in any order and $F'=F+v$
for their extension by $v$. With $Z$ constant on tree edges and
$Z=Y_F$ on witness edges, the chain rule and Fano give
\[
 I(U;V\mid S,Z)\ge I(U;V\mid Z)+d-2\lambda-f .
\]
Retaining parent terms in the tree expansion and exposing the
witnesses as in~\eqref{eq:core-witness} therefore bounds
\begin{align*}
 &H(X_C\mid S,Y_C)+\sum_v I(Y_v;X_{C-v}\mid S,X_v,Y_F)\\
 &\qquad+\sum_v I(X_v;Y_v\mid Y_F)
 \le\varepsilon d+(2k-1)(2\lambda+f).
\end{align*}
Use the pointwise version with surprisal $\ell$ and information
density $\imath$ as defined in Appendix~\ref{app:stability}.
Each displayed nonnegative expectation tends to zero. For an
information density $j$ this implies $j\to0$ in probability by the
likelihood estimate preceding~\eqref{eq:cost}. In the pointwise
expansion of $\ell(X_C\mid S)$ the additional term at witness $v$ is
\begin{align*}
 &\ell(S\mid X_v,Y_F)-\ell(S\mid X_v,Y_{F'})\\
 &\qquad +\ell(S\mid Y_{F'})-\ell(S\mid Y_F).
\end{align*}
The second surprisal vanishes in probability by Fano. The other
three tend to $d$ since $d-\ell(S\mid Z)$ is an information density
of mean at most $\lambda$ for each private subview $Z$. This proves
the concentration assertion.

Keep $R_s=\{x_C:p(x_C\mid s)>1/(n+1)\}$. These sets each have at
most $n$ rows and $X_C\in R_S$ with probability tending to one. Let
$A_v$ be their combined projections and form the tables. Let $E$
require row membership and correct decoding on all $2k-1$ pairs;
$p=P(E^c)=o(1)$. On $E$ there are at most $qn\,q^{kqn}$ atoms.
For a law $u$ on the supported atoms there, take all residuals
$F_{s,z}(u)=q u(s,z)-u(z)$ for the $k+1$ required private views.
By Pinsker and removal of mass $p$, for $\pi=P^*(\cdot\mid E)$,
\[
 (1-p)\|F(\pi)\|_1\le2q(k+1)(\sqrt{\lambda/2}+p).
\]
We need more than a distance estimate for linear constraints as
in Hoffman~\cite{Hoffman}: the corrected law must be dominated after
scaling. Cut the simplex by the closed signs of the residuals at $\pi$.
Their norm is affine on this polytope. Up to relabeling there are
only finitely many possible supports and sign choices. Thus positive
vertex norms have a common positive lower bound if any exist. In a
vertex decomposition of $\pi$ the weight of nonzero-residual vertices
is $O_{k,q}(p+\sqrt\lambda)$. Normalize the remaining vertices to get
$Q$ with $(1-r)Q\le P^*|_E$ and $r=O_{k,q}(p+\sqrt\lambda)$.
Privacy is exact, the secret is uniform by summation of the residuals,
and recovery is inherited on this support.

By~\eqref{eq:core-witness}, $H_Q(X_C\mid S)\ge kd$. The row cap
forces equality, so every $R_s$ has $n$ rows, uniform under $Q$.
All core marginal masses are multiples of $1/n$ by privacy. Their
entropy sum lies in a finite set and by concavity is at most
$(2k-1+\varepsilon)d/(1-r)$. The core bound therefore forces exact
sum equality for sufficiently small defects. Thus $Q_{X_v}=U_{A_v}$,
and domination makes these the leading labels since every retained
mass is at least $(1-r)/|A_v|$ and the outside mass is at most $r$.
On each edge every retained pair occurs by independence at equality.
Consequently the tree factorization~\eqref{eq:core-factor} assigns
positive mass to every compatible retained tuple at that secret.
This proves the row description and improves the bound on the same
$p$ to $p\le k\beta+(2k-1)\eta$, where
$\beta=\max_v P(X_v\notin A_v)$.

The original marginal conditioned on $A_v$ is within $2r$ of uniform
in total variation. Its divergence is $O_{k,q}(r^2)$ by $\ln x\le x-1$
applied to the likelihood ratio. Splitting each entropy according to
membership, with $\beta_v=P(X_v\notin A_v)$, gives
\[
 H(X_v)-\ln|A_v|\ge H_{\rm bin}(\beta_v)
 -\beta_v\ln|A_v|-O_{k,q}(r^2).
\]
Sum and use the exact cut product and $|A_v|\le qn$. For small
$\beta$, all binary terms less the linear losses are nonnegative, so
\[
 \beta\ln(1/(qn\beta))\le\varepsilon d+O_{k,q}(\beta^2+\eta^2+\lambda).
\]
Absorb $\beta^2$ since $\beta=o(1)$ and invert near zero. This gives
\eqref{eq:joint-tail} and then the asserted bound on $r$.
\end{proof}

\subsection{The sharp marginal rate at fixed allowed size}

\begin{theorem}\label{thm:sharp-rate}
Fix $k,q$ with $q=t^k$ for an integer $t\ge2$, and let $\varepsilon$ tend to zero.
Uniformly over the laws above and over $v\in C$,
\[
 \min_{\varnothing\ne A\subseteq\supp X_v}\|p_v-U_A\|_{\rm TV}
 =O_{k,q}\!\left(\frac{\varepsilon}{\log(1/\varepsilon)}\right).
\]
One may use $|A|=M$. This order cannot be improved, even for a given
forest and a chosen vertex of a maximum core.
\end{theorem}
\begin{proof}
Uniformize the prior. Theorem~\ref{thm:joint} applies with sum excess
at most $k\varepsilon d$ and zero defects. The retained cardinalities
are bounded integers; domination gives
$(1-r)\ln|A_v|\le(\alpha+\varepsilon)d$. Thus each is at most $M$
eventually, and the product forces equality. In particular
\begin{equation}\label{eq:linear-trim}
 \max_v\|p_v-U_{A_v}\|_{\rm TV}=O_{k,q}(p),
\end{equation}
where $p$ is the probability of missing the retained rows in that
proof. This is $O_{k,q}(\ell_0(\varepsilon))$.

For sharpness, start with an attaining scheme and split one symbol
of the chosen share of mass $1/M$ into two symbols of masses
$1/M-a$ and $a$ by independent local randomness. Recovery and privacy
persist. The extra entropy is $H_{\rm bin}(Ma)/M\sim a\log(1/a)$
as $a\downarrow0$. The original $M$ symbols give distance $a$.
Omitting any other symbol loses at least $1/M-a$, and keeping all
symbols gives distance at least $1/(M+1)-a$. Hence for small $a$ the
best distance is $a$. Choosing $a$ to make the extra entropy
$\varepsilon d$ proves sharpness.
\end{proof}

\section{An explicit gap at forbidden sizes}\label{sec:gap}

The marginal estimate~\eqref{eq:trim} already gives a positive gap.
Under the hypotheses of Theorem~\ref{thm:stability} with $k\ge2$,
choose a leaf $v$ of the core tree. For $m=1$ the right side of
the cardinality estimate is $(4K_1+5)k\varepsilon\ln q$.
Using the integrality of $|A_v|$ gives, with $M=q^{2-1/k}$,
\[
 \varepsilon\ge R_{k,q}:=
 \frac{\operatorname{dist}(M,\mathbb Z)}
      {M(4K_1+5)k\ln q}.
\]
If $q$ is not a $k$th power, $M$ is not an integer since
$\gcd(2k-1,k)=1$. We now derive a different quantitative estimate,
independent of Theorems~\ref{thm:stability} and~\ref{thm:sharp-rate},
by counting possible neighboring symbols separately for each secret
before averaging. This tests integrality at the smaller scales
$q^{1/k}$ and $q^{1-1/k}$.

\begin{theorem}[Arithmetic gap with defects]\label{thm:gap}
Consider a core of order $k\ge2$ satisfying~\eqref{eq:core-hyp} with
the allowances in~\eqref{eq:defects}. Let
$\varepsilon=\max_{v\in C} H(X_v)/d-(2-1/k)$ on the core. For either
$x=q^{1/k}$ or $x=q^{1-1/k}$ put $n=\lfloor x\rfloor$ and
\[
 y=\frac{(x-n)(n+1-x)}{x^2+n(n+1)},\qquad C_0=6+9d.
\]
Then
\begin{equation}\label{eq:fractional}
\begin{aligned}
 k\varepsilon d&+2(k-2)\left(1+\frac{2}{kC_0}\right)L+5(2+d)b\\
 &\ge \frac{[y-3(1+y)b]_+}{8+C_0/x} .
\end{aligned}
\end{equation}
In particular, if $q$ is not a $k$th power,
\begin{equation}\label{eq:explicit-gap}
\begin{aligned}
 \varepsilon&\ge\frac{1}{72k^3(q+1)q^{1/k}d}\\
 &\qquad-\frac{2(k-1)L+(11+5d)b}{kd}.
\end{aligned}
\end{equation}
Both bounds apply to a maximum forest core and to a transversal
in a witnessed substitution. For perfect schemes the zero-defect bounds hold with
$\varepsilon$ computed under any original secret law on $q$ points.
\end{theorem}

In particular, for a uniform six-symbol secret on $P_4$ there is no
Fano term in~\eqref{eq:fractional}. Even with $\eta=10^{-5}$ and
$\lambda=2\cdot10^{-10}$ the ratio exceeds $1.50023$. The constants
are lower-bound certificates, not estimates of the true optimum.

\subsection{Counting after deleting exceptional mass}
The proof uses two measures. We keep the original law $P$ for all
entropy estimates. For integer counting we remove a small amount of
mass, without normalizing the remainder. The distinction matters:
conditioning on success need not preserve even perfect privacy.

Choose a leaf $i$ in the core tree and its neighbor $j$. Put
$A=X_i$, $B=X_j$, $D=Y_i$, $E=Y_j$ and $Z=Y_{C\setminus\{i,j\}}$.
The path $D,A,B,E$ has three decoders and the three private views
$(D,E,Z),(B,D,Z),(A,E,Z)$. Write $p_z$ for the original conditional
law given $Z=z$.

\begin{lemma}[Dominated path law]\label{lem:subpath}
There is a measure $G\le P$ missing mass $r\le3b$ such that $A,B$
decode correctly on its support. With
$G_z(s,a,v)=G(s,a,v,z)/P(z)$ and $G_z(a,v)=\sum_s G_z(s,a,v)$,
\begin{equation}\label{eq:collide}
\begin{gathered}
 \sum_s\max_v G_z(s,a,v)\le q^{-2},\qquad
 \sum_v G_z(s,a,v)\le p_z(a)/q,\\
 \sum_{a,v}G_z(a,v)^2\le q^{-3}.
\end{gathered}
\end{equation}
The reversed path admits its own such measure.
\end{lemma}
\begin{proof}
For a private view $J$, imposing a pointwise upper bound
$P_J(j)/q$ on the mass at $(s,j)$ costs at most
$\delta=\sqrt{\lambda/2}$ by Pinsker. Indeed, remove just the positive
excess from each fiber, proportionally. Further deletion preserves
all ceilings.

First keep $BE$-correct outcomes and impose this ceiling for
$(D,E,Z)$. The resulting marginal $\nu$ on $(B,D,Z)$ has loss at
most $b$. For fixed $(v,u,z)$, each value of $E$ permits only one
secret given $B=v$; thus $\nu(v,u,z)\le P(u,z)/q$.
Start again from $P$, delete failures of $DA$ and $AB$ and impose
\[
 G(s,v,u,z)\le\nu(v,u,z)/q,\qquad G(s,a,z)\le P(a,z)/q .
\]
These cost at most $\delta+b$ and $\delta$, respectively, by
comparison first with the original private marginals. Hence
$r\le2\eta+2\delta+b=3b$. The decoder $g$ on $DA$ gives
\[
 G_z(s,a,v)\le q^{-2}\sum_{u:g(u,a)=s}p_z(u),
\]
which proves the first inequality. The second is the imposed ceiling.
Since different secrets have disjoint pair supports, summing the
squares costs at most $\sum_a(p_z(a)/q)q^{-2}$. Reverse the roles
of the endpoints and middle vertices for the last assertion.
\end{proof}

\subsection{Counting neighbors separately under each secret}
Let $M_A=q^{2-1/k}$, $M_B=q^{1+1/k}$ and define, under $P$,
\[
 U=\ln(M_A p_A(A)),\quad V=\ln(M_B p_Z(B)),\quad T=U+V.
\]
Here $p_A$ is unconditional and $p_Z(B)$ denotes $p(B\mid Z)$.
Use bars to clip at $\pm1$. Put $\mu_U=\mathbb E\bar U$ and similarly
for $V$, $J=\mathbb E(\bar U^2+\bar V^2)$, and let $W$ be the entire
left side of~\eqref{eq:fractional}.

\begin{lemma}[Product comparison]\label{lem:product}
With this notation $W\ge0$ and
\begin{align}
 |\mu_U|+|\mu_V|&\le C_0 W,\qquad J\le9W+C_0^2W^2,\label{eq:clipped}\\
 -\mu_U-\mu_V&\le W+2\sqrt{WJ}.\label{eq:clipped-sum}
\end{align}
\end{lemma}
The proof in Appendix~\ref{app:clip} uses the collision inequality
in~\eqref{eq:collide}. We use its row inequality next.

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
First take $x=q^{1/k}$, $n=\lfloor x\rfloor$, $h=n(n+1)$.
Choose subsets $C_z,D_z$ of the two alphabets, and write
\[
\begin{gathered}
 a_0=\mathbb E_Z|C_Z|/M_A,\quad b_0=\mathbb E_Z|D_Z|/M_B,\\
 p_0=\Pr(A\notin C_Z),\quad p_1=\Pr(B\notin D_Z).
\end{gathered}
\]
Use $p_{asv}=qG_z(s,a,v)$, not a renormalized conditional law.
Fix $z,a$ with $p_z(a)>0$. For each secret let $m_s$ count the
$v\in D_z$ with $p_{asv}>0$, and put
$t_s=\sum_{v\in D_z}p_{asv}/p_z(a)$. Then $0\le t_s\le1$,
$\sum_s m_s\le |D_z|$ by recovery, and
\[
 (2n+1)t_s\le m_s+h\max_v p_{asv}/p_z(a).
\]
Indeed for $m_s>0$ multiply $2n+1\le m_s+h/m_s$ by $t_s$, using
$(m_s-n)(m_s-n-1)\ge0$ and $t_s/m_s\le \max_v p_{asv}/p_z(a)$.
The case $m_s=0$ is immediate. Sum over $s$,
multiply by $p_z(a)/q$ and sum over supported $a\in C_z$.
The left side becomes $(2n+1)G_z(C_z\times D_z)$.
By~\eqref{eq:collide} the right side is at most
$|D_z|/q+h|C_z|/q^2$. Averaging over $Z$ gives
\begin{equation}\label{eq:integer-count}
 (2n+1)(1-r-p_0-p_1)\le x b_0+(h/x)a_0 .
\end{equation}
Counting zero conditional masses in $C_z$ only enlarges the right side.

Let $R_A=(2n+1)x/h$, $R_B=(2n+1)/x$ and $\omega=h/(x^2+h)$.
Use $C_z=\{a:U(a)\ge-\log R_A\}$ independent of $z$ and
$D_z=\{v:V(v,z)\ge-\log R_B\}$, taking only positive symbols for
the corresponding likelihoods. For $H_R(u)=\min(\exp(-u),R)$,
\[
 \mathbb E H_{R_A}(U)=a_0+R_Ap_0,\qquad
 \mathbb E H_{R_B}(V)=b_0+R_Bp_1.
\]
Thus, since $(2n+1)x/(x^2+h)=1+y$,~\eqref{eq:integer-count} implies
\begin{equation}\label{eq:h-count}
 (1+y)(1-r)
 \le\omega\mathbb E H_{R_A}(U)+(1-\omega)\mathbb E H_{R_B}(V).
\end{equation}
For $x=q^{1-1/k}$ transpose the count, using the reversed path in
\eqref{eq:collide}. With the thresholds recomputed at this $x$, the
right side of~\eqref{eq:h-count} becomes
$\omega\mathbb E H_{R_A}(V)+(1-\omega)\mathbb E H_{R_B}(U)$.
The underlying product comparison is unchanged:
we still threshold the unconditional law of $A$ and the conditional
law of $B$ given $Z$.

Put $y'=[y-3(1+y)b]_+$. For $n\le x<n+1$ we have
$1/3\le\omega\le2/3$ and $|\omega-1/2|\le1/(2x)$, since
$|x^2-h|\le x$. Pair each threshold $R$ with its coefficient $a$,
so $aR=1+y$. Then
\[
 aH_R(u)\le a(1-\bar u)+\bar u^2/2.
\]
For $|u|\le1$ use the exponential series and
$(2/3)(\exp(1)-2)<1/2$. For $u>1$ use $a/e<1/2$; for $u<-1$ use
$1+y\le1+1/12<2a+1/2$. Thus~\eqref{eq:clipped}--\eqref{eq:h-count}
and $r\le3b$ give, in either orientation,
\begin{align*}
 y'&\le W/2+\sqrt{WJ}+C_0W/(2x)+J/2\\
 &\le P_xW+Q_0W^2,\quad P_x=8+C_0/(2x),\quad Q_0=2C_0^2/3,
\end{align*}
where $\sqrt{WJ}\le3W/2+J/6$. Since $y'\le y\le1/(4x^2)$,
\[
 W\ge\frac{2y'}{P_x+\sqrt{P_x^2+4Q_0y'}}
 \ge\frac{y'}{8+C_0/x}.
\]
This proves~\eqref{eq:fractional}.

For forbidden $q$ take $x=q^{1/k}$. Then $n^k\le q-1$ and
$(n+1)^k\ge q+1$. Integrating the derivative of $s^{1/k}$ on
$[q-1,q]$ and $[q,q+1]$ gives
$\min(x-n,n+1-x)\ge x/[k(q+1)]$.
Since the larger distance is at least $1/2$ and
$h\le x^2+x$, we have $y\ge1/[6k(q+1)x]$. Moreover $8+C_0/x\le14+9k/\exp(1)\le12k$ and
$3(1+y)/(8+C_0/x)\le1$. Substitution in~\eqref{eq:fractional} gives
\eqref{eq:explicit-gap}. For zero defects, reweighting preserves all
share marginals and can only lower the ratio.
\end{proof}

To compare the estimates, let $B^{\rm ar}_{c,q}$ be the first term on the right
in~\eqref{eq:explicit-gap}. For fixed $c\ge2$ and $q$ tending to
infinity through nonpowers, $\operatorname{dist}(M,\mathbb Z)\le1/2$
gives
\[
 \frac{B^{\rm ar}_{c,q}}{R_{c,q}}
 \ge \frac{(4K_1+5)q^{2-2/c}}{36c^2(q+1)}
 \longrightarrow\infty,
\]
since $K_1=(8+\ln q/\sqrt{2})^2$. This compares two lower bounds;
it does not identify the asymptotic order of the true gap.

On the four-vertex path $P_4$ at $q=6$, the direct rounding estimate
from~\eqref{eq:trim} gives a ratio above $1.500016$;
\eqref{eq:explicit-gap} gives more than $1.500056$ and
\eqref{eq:fractional} gives more than $1.500337$.
The exact cost at six symbols is not determined here. Nor can the
gap be bounded below independently of $q$ when $c>1$: restricting
an optimal forest scheme on $t^c$ symbols to $t^c-1$ equiprobable
secrets preserves all share marginals and gives ratio at most
$(2c-1)\ln t/\ln(t^c-1)\to 2-1/c$.

\subsection{The exact one-bit threshold on paths and forests}
\begin{theorem}\label{thm:onebit}
For the four-vertex path,
\[
 \boxed{\widetilde\sigma_2(P_4)=\sigma_2(P_4)=\log_2 3.}
\]
In any perfect scheme with two possible secrets, at least one middle
entropy is at least $\ln3$. If both are at most $\ln3$, both middle
shares are uniform ternary. For a forest of core number two the
one-bit cost equals $\log_2 3$ exactly when it contains no induced
$P_6$; otherwise the cost is strictly greater.
\end{theorem}
\begin{proof}
Use a fair prior by reweighting and order marginal masses as
$p_1\ge p_2\ge\cdots$, padding with zeros. Put
\[
 R=\sum_i(p_i-1/3)_+,\qquad t=\sum_{i>3}p_i .
\]
For the two middle shares $A,B$ we claim
\begin{equation}\label{eq:binary-tail}
 t(B)\ge 3R(A)/4,\qquad t(A)\ge 3R(B)/4 .
\end{equation}
Fix a row $a$ of mass $p$. Write $w_{sv}=P(A=a,B=v\mid S=s)$.
Each secret has row sum $p$, their column supports are disjoint and
$\sum_s\max_v w_{sv}\le1/2$ by~\eqref{eq:collide} with $G=P$,
$Z$ constant and $w_{sv}=2G_z(s,a,v)$.
Let $\delta_s$ be its row mass outside the three heaviest columns
of the marginal of $B$. If one secret is absent in those columns,
$\sum_s\delta_s\ge p\ge(3p-1)/2$. Otherwise the two secrets use at
most one and two slots respectively, after an exchange. Thus
\[
 1/2\ge (p-\delta_0)+(p-\delta_1)/2
 \ge 3p/2-\delta_0-\delta_1 .
\]
Average the two losses and sum over rows, then transpose. This proves
\eqref{eq:binary-tail}.

We show that $p_1\le1/2$ and $t\ge3R/4$ imply $H(p)\ge\ln3$ with
equality only for the uniform ternary law. This is immediate for
$R=0$. Otherwise write $x=p_1$, $y=p_2$, $u=1-x-y=p_3+t$ and
let $h$ denote ternary entropy.

If $y\ge u$, bounding all masses after the second by $p_3$ inside
the logarithms gives $H(p)\ge h(x,y,u)+u\ln(u/p_3)\ge h(x,y,u)+t$.
If $y\ge1/3$ then $u=1/3-R\ge3R/4$; otherwise $R=x-1/3\le1/6$.
Thus $R\le4/21$, $x\le1/3+R$, $u\ge1/3-R$. The sorted triple is
majorized by $(1/3+R,1/3,1/3-R)$. By concavity and symmetry its
entropy deficit is at most that of the latter triple, say $D(R)$.
Since $D'(r)=\ln((1+3r)/(1-3r))$ is convex on $[0,4/21]$ and
vanishes at zero, integration of its chord gives
\[
 D(R)\le R D'(R)/2\le R\ln(11/3)/2<3R/4\le t .
\]

If $y<u$, put $a=(1-x)/2$. Then $y<a<u$, $R=x-1/3\le1/6$
and $p_3\le a-t/2$ since $p_3\le y$. Bounding the second and later
masses separately inside the logarithms gives
\[
 H(p)\ge h(x,a,a)+u\ln\frac{a}{a-t/2}\ge h(x,a,a)+t/2 .
\]
Concavity on the segment from uniform to $(1/2,1/4,1/4)$ gives
$\ln3-h(x,a,a)\le3R\ln(9/8)<3R/8\le t/2$. This proves the claim.

The middle shares satisfy the atom cap $1/2$. Apply the claim to
the one with smaller $R$ using~\eqref{eq:binary-tail}. If both
entropies are at most $\ln3$, its tail vanishes, forcing $R=0$ for
the other share, which must also be uniform ternary.

For the upper bound use the classical construction~\cite[Example~3.1
and following remarks]{BS}. For a uniform permutation $(x,y,z)$ of
three colors use the two rows
\[
 (x,x,y,y,z),\qquad (x,z,z,y,y)
\]
for the two secrets on $P_5$, and restrict to $P_4$ as needed.
Adjacent equality decodes; the maximal private views are the uniform
permutation on sites $135$ and uniform distinct pairs on $14,24,25$.

The entropy argument also applies on a countable perfect path since
all probability sums in the row argument are nonnegative. At the
ceiling $\ln3$ every four-site window therefore has ternary middle
shares. Yamamoto~\cite[Lemmas~2--3 and rule (F1)]{Yamamoto} gives the
corresponding bounded-capacity structure. For clarity, the four-site
conclusion applies even to countable endpoints: replace them first
by their finite decoder tables on the three middle labels. Lemma~2
gives uniform endpoint colors and the four-site law above. Each color
is a function of its original share, so the entropy ceiling forces
bijective relabeling on support. On $P_6$ align the adjacent matching
bijections successively to equality. The labels on each four-site
window then differ from the displayed convention by just a common
permutation. The overlapping windows force
$(x,x,y,y,z,z)$ and $(x,z,z,y,y,x)$, violating endpoint privacy.
The countable minimum in~\eqref{eq:closure} gives strictness.

In a forest with core number two, the nonleaves in any nonstar
component form a path: a vertex of degree at least three with two
nonleaf neighbors gives a three-vertex core. Internal vertices of
that path therefore have no attached leaves. After identifying
sibling leaves at each end the component is a path. In the absence
of $P_6$ it has four or five vertices, so copy the endpoint shares
back to the leaves. Use independent masks across components given
the secret, the usual additive scheme on stars, and constants on
isolates. Restriction to an induced $P_4$ gives the lower bound.
This proves the forest assertion.
\end{proof}

\section{When the infimum is optimal}\label{sec:attain}
\begin{corollary}[Robustness of the spectrum]\label{cor:limit}
Let $G$ be a forest or a substitution with complete multipartite
modules as in Theorems~\ref{thm:forest} and~\ref{thm:classification}.
Then, at every $q\ge2$,
\begin{equation}\label{eq:robust}
 \widetilde\sigma_q(G)=\alpha
 \quad\Longleftrightarrow\quad \sigma_q(G)=\alpha
 \quad\Longleftrightarrow\quad q\in\spec(G).
\end{equation}
The zero-defect bounds~\eqref{eq:explicit-gap}, \eqref{eq:parts-gap}
and~\eqref{eq:oa-gap} hold for $\widetilde\sigma_q$ whenever their
respective hypotheses hold.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:limit} take a minimizing countable perfect law. All finite tuples of limiting variables
have finite entropy by subadditivity. Thus the two chain rules in
Section~\ref{sec:core} apply without infinite differences. At equality,
the conditional laws in~\eqref{eq:core-fibers} already have finite
support. The factorization and edge argument use only supported atoms
and sums of nonnegative probabilities, so Theorem~\ref{thm:core} still
forces finite uniform core marginals. The forest construction now
proves the assertion for forests. In a substitution, every module
vertex is in a transversal core. At equality its support has size
$M=q^\alpha$. Replacing each witness by its finite table of decoders
is now exact: a witness $y_i$ records, for each neighboring
vertex and each of its $M$ labels, the secret returned by that edge
decoder, filling unused entries arbitrarily. This uses at most
$q^{M|V(H_i)|}$ tables and is local, so it preserves privacy and
cannot increase entropy. This yields a finite perfect scheme at $\alpha$. Conversely,
attainment gives a constant sequence, and the core bound excludes
any smaller limit.

All the indicated finite perfect lower bounds apply to
$\widetilde\sigma_q$ by~\eqref{eq:closure}. No infinite-alphabet
extension of the quantitative arguments is necessary.
\end{proof}

The same proof gives an attainment principle beyond these families.
Suppose connected sets of order $c$, each with distinct independent
outside witnesses adjacent only to their own vertex within the set,
have a union $U$ meeting every edge of a graph. If
$\widetilde\sigma_q(G)=2-1/c$, all shares in $U$ have finite support
in the minimizing law. The remaining vertices form an independent
set. At each such vertex keep only its decoder for each neighbor
and each supported symbol there. The result is a perfect finite
scheme at this ratio. The argument makes no claim of finite attainment
at a larger fixed-size infimum.

The fixed prior matters. On the four-vertex path, give a fifth secret
probability $p$, distribute $1-p$ equally over four others, and encode
the fifth exactly as the first in an optimal four-secret scheme.
Privacy is exact and every edge has error $p$, but the ratio tends
to $3/2$ as $p\downarrow0$. Thus a support-size constraint alone,
with a prior allowed to change along the sequence, would not give
\eqref{eq:robust}.

\section{Source blocks and fixed-size costs}\label{sec:blocks}
\subsection{Prescribed source laws on forests}

Suppose the secret consists of \(n\) independent draws from a law \(P\)
with support size \(r\ge 2\). The entire block is shared as one secret:
there is no restriction on how different coordinates are encoded together.
For any prescribed secret law \(Q\), write \(\sigma(G;Q)\) for the
infimum of the entropy ratio with that law.

\begin{corollary}[Optimal block lengths]\label{cor:blocks}
Let \(G\) be a finite forest with an edge and maximum core size \(c\).
For \(P\) as above, put
\[
\begin{gathered}
 \alpha=2-1/c,\qquad \lambda_P=\frac{\log r}{H(P)},\\
 L=\frac{c}{\gcd(c,g)},\qquad g=\gcd\{v_p(r):p\text{ prime},\ p\mid r\},
\end{gathered}
\]
where \(v_p(r)\) is the exponent of \(p\) in \(r\).
For every positive integer \(n\),
\[
 0\le \sigma(G;P^{\otimes n})-\lambda_P\alpha
 \le \frac{\lambda_P(2c-1)}{n\log r}\,r^{-n/c}.
\]
The left inequality is an equality exactly when \(L\mid n\), and
then a finite scheme realizes the infimum. If \(L\nmid n\), the excess
is at least \(\lambda_P/[72c^3(r^n+1)r^{n/c}n\log r]\).
Thus \(L\) is the least positive block length at which a finite scheme
attains \(\lambda_P\alpha\). In particular, independent fair bits attain
the optimal forest ratio precisely at block lengths divisible by \(c\).
For every \(P\) as above,
\[
 \lim_{n\to\infty}\sigma(G;P^{\otimes n})=\lambda_P\alpha,
\]
which is strictly larger than \(\alpha\) if \(P\) is nonuniform.
\end{corollary}

\begin{proof}
For any law \(Q\) of support size \(q\ge2\), the reweighting argument
of Section~\ref{sec:core} works in both directions between \(Q\) and
the uniform law on the same support. The conditional laws of the shares
given the secret are unchanged. Recovery is preserved, and every
independent-set view keeps its law because that law is the same at each
secret value. Thus the possible values of \(\max_v H(X_v)\) are the
same for all these priors. Since \(H(Q)\le\log q\), the uniform prior
minimizes the ratio for each such conditional law. Taking infima gives
\[
 \sigma(G;Q)=\frac{\log q}{H(Q)}\,\sigma_q(G).
\]
Apply this with \(Q=P^{\otimes n}\), so \(q=r^n\) and \(H(Q)=nH(P)\).
By Theorems~\ref{thm:forest} and~\ref{thm:gap},
\(\sigma_q(G)=\alpha\) exactly when \(q\) is a \(c\)th power, with
attainment in that case. Reweighting preserves attainment for the
prescribed law. The power condition is \(c\mid n v_p(r)\) for every
prime \(p\mid r\), equivalently \(c\mid ng\), or \(L\mid n\).
In the other cases the stated lower bound is Theorem~\ref{thm:gap}
at \(q=r^n\), scaled by \(\lambda_P\).

Finally, set \(x=q^{1/c}\), \(t=\lceil x\rceil\). Restrict an optimal
scheme for \(t^c\) secrets to any \(q\) of them, uniformly. The same
privacy argument preserves all share marginals. Hence
\[
 0\le \sigma_q(G)-\alpha
 \le \frac{(2c-1)\log(t/x)}{\log q}
 \le \frac{2c-1}{q^{1/c}\log q},
\]
using \(\log(t/x)\le (t-x)/x\le 1/x\).
Multiplication by \(\lambda_P\) gives the upper bound. Its right-hand
side tends to zero, and \(H(P)<\log r\) for a nonuniform source.
\end{proof}

\subsection{Prescribed source laws on substitutions}
\begin{corollary}\label{cor:sub-blocks}
Let $G$ be a witnessed substitution with complete multipartite modules,
and let $P,r,\lambda_P$ be as in Corollary~\ref{cor:blocks}. Then
$\sigma(G;P^{\otimes n})\to\lambda_P\alpha$. For all sufficiently
large $n$,
\[
 0\le\sigma(G;P^{\otimes n})-\lambda_P\alpha
  \le\frac{\lambda_P(2c-1)}{n\ln r}\,r^{-n/c}.
\]
At any positive $n$, equality with the limit holds exactly when
$r^n\in\spec(G)$ and then a finite scheme attains it. For $r=p^a$
with $p$ prime this is equivalent to $c\mid an$ and $r^n>k$.
\end{corollary}
\begin{proof}
Reweighting gives $\sigma(G;P^{\otimes n})=\lambda_P\sigma_{r^n}(G)$
for any graph. Now apply Corollary~\ref{cor:limit} and the prime-power
criterion. For the upper bound put $t=\lceil r^{n/c}\rceil$.
Section~\ref{sec:arrays} gives an optimal scheme on $t^c$ symbols
for every sufficiently large $t$ with this fixed $k$. Restrict it to
$r^n$ symbols and apply the preceding logarithm estimate.
\end{proof}

More generally, for a source of size $r=\prod_p p^{a_p}$, put
$g=\gcd_p a_p$, $\ell=c/\gcd(c,g)$ and $u=\min_p p^{a_p}$,
over the prime divisors of $r$. The earliest length attaining the limit lies
between $\ell\lceil\log_r(k+1)/\ell\rceil$ and
$\ell\lceil\log_u(k+1)/\ell\rceil$. Necessity follows from the
power and part-count conditions. For sufficiency at the upper
bound, every maximal prime-power factor of $r^n$ is a $c$th power greater
than $k$, so use the independent product. In particular all
sufficiently large multiples of $\ell$ attain the limit, and lengths
outside these multiples are forbidden.

\subsection{A fixed-size cost correction}\label{sec:finite-cost}
An unbounded separation at fixed $q$ is itself a consequence of
classical results. A clique of size $n$ forces a ratio at least
$\log_q n$ by the Kilian--Nisan collision count~\cite{CCX,Bogdanov}.
A clique of order at least three with one pendant leaf has unrestricted ratio $3/2$ by
Gyarmati and Ligeti~\cite[Lemma~2.10]{GL}. We sharpen the
clique bound on a related family of substitutions.

For $k\ge1$, let $J_k$ be the path $A-B-C-D$ with $B$ replaced by a $k$-clique
$B_1,\ldots,B_k$. Both $J_k$ and the graph obtained by deleting all
edges within its middle clique have unrestricted optimum $3/2$ by
Theorem~\ref{thm:classification}; the latter attains it at $q=4$ for
every $k$.

\begin{theorem}\label{thm:correction}
Fix $q\ge2$ and a prime $b\ge q$. Let $m$ be the least integer
at least $k+b$ with $m\equiv0\pmod b$ and
$m\equiv1\pmod{(q-1)!}$. Then
\begin{equation}\label{eq:clique-correction}
 \log_q(k+2-1/q)\le\sigma_q(J_k)\le\log_q m.
\end{equation}
Consequently $\sigma_q(J_k)=\log_q(k+1)+\Theta_q(1/k)$ as $k\to\infty$.
\end{theorem}

\begin{proof}
For the lower bound sample two independent share rows under distinct
secrets and write $p_V$ for the probability that they agree on a
private view $V$. The clique $A,B_1,\ldots,B_k$ allows agreement on
at most one column. Agreement on $C$ without agreement on $A$ is
disjoint from all these events because $C$ is adjacent to every $B_i$.
Thus
\[
 1\ge \sum_i p_{B_i}+p_A+p_C-p_{(A,C)}.
\]
The private views $(A,C)$ and $(A,D)$, and recovery by $(C,D)$,
allow us to use the conditional atom bound given $A$. It gives
$\Pr(X_C=c_0\mid X_A=a)\le1/q$ for every supported $a$ and
every $c_0$. The overlap $p_{(A,C)}$ is therefore at most $p_A/q$.
Each singleton agreement probability is at least $q^{-\rho}$ by
Jensen after uniformizing the secret. This gives the lower bound.

The Chinese remainder theorem provides $m$, with
$k+b\le m<k+b+b(q-1)!$. In $\Z/m\Z$, let $R$ be uniform, $H$
the subgroup of order $b$, and $T(R)$ the coset of $R$ modulo $H$.
Independently take $U$ uniform on $\Z/q\Z$ and $S$ uniform on
$\{0,\ldots,q-1\}$. Write $S'$ for its image modulo $q$.
Choose $k$ distinct slopes $\lambda_i$ outside $H$ and give the shares
\[
\begin{gathered}
 X_A=T(R),\quad X_{B_i}=R+\lambda_i S,\\
 X_C=(T(R),U+S'),\quad X_D=U .
\end{gathered}
\]
Every nonzero difference of secrets is a unit modulo $m$.
Two slope outputs recover $S$: otherwise the difference of two
distinct slopes times such a unit would vanish. One slope and
the coset recover $S$ because multiplication by a unit maps
$H$ onto itself. The last edge $CD$ recovers by subtraction.
The maximal independent sets are $AC$, $AD$, and $B_iD$;
their views have the same law for each secret by independence
and uniformity of the masks. The largest entropy is $\ln m$:
the slope outputs have that entropy, and $C$ has entropy
$\ln(m/b)+\ln q\le\ln m$. This proves the upper bound.
For the asymptotic statement take $b$ to be the least prime at least
$q$. Subtracting $\log_q(k+1)$ bounds the difference between
$\log_q(1+(1-1/q)/(k+1))$ and
$\log_q(1+(b+b(q-1)!-1)/(k+1))$, as claimed.
\end{proof}

\section{Verification and scope}\label{sec:verification}
The supplementary material includes Lean~4 proofs~\cite{demoura2021,mathlib2020}
and a declaration index. The base development checks the eleven forest
results of~\cite{ForestPreprint} and the substitution results
of~\cite{TreePreprint}, including finite attainment at the optimum,
the prime-power construction and the matched graphs. Its perfect-law
arithmetic bound uses $19/2$ in place of $8$ in~\eqref{eq:fractional}.
The base design gap is the earlier one. The classical existence,
completion and nonexistence theorems on designs are external.

Six additional Lean modules check the following steps:
\begin{itemize}
\item Fano's inequality, Lemma~\ref{lem:approx-contract} and the
representative entropy bound on a substitution;
\item the perfect conditional array threshold with the atom cap given,
and the noisy missing-cell argument on a finite conditional law;
\item conditional collision counting, including averaging over $W$
with the union bound on the two errors;
\item finite-box tightness, subsequence extraction, entropy lower
semicontinuity and passage to perfect recovery and privacy for ranked
graph sequences with vanishing cell discrepancies;
\item upper-envelope balancing and its cost, the binary row inequality
from its slot cases, and the scalar inversion of the noisy clipping
estimate.
\end{itemize}
The finite repair construction, general closure, full noisy bounds,
compatible-table criterion, joint stability and exact binary theorem
are written proofs; we do not claim end-to-end formal verification of
these results. The supplement records axiom checks and provides exact
finite examples, including checks of the repair construction and
numerical certificates. These checks are not premises of the proofs.

\section{Conclusion}\label{sec:conclusion}
With a fixed uniform secret, vanishing imperfections do not reduce
the optimal cost on any finite access structure. At finite error the
two-bit example still separates graphs with identical degrees, clique
number and unrestricted optimum. For a single bit the three-symbol
construction is optimal on $P_4$ but the same entropy budget is
impossible on $P_6$. What is the exact one-bit cost on $P_6$? More
generally, the countable minimum leaves open whether a finite
minimizer always exists. For composite orders the table criterion
still involves simultaneous witness entropy constraints. We do not
know whether arbitrary feasible weights there can be replaced by
rational ones.

\appendix
\section{Proof of the marginal estimates}\label{app:stability}
\begin{proof}
For a random variable $Z$ put $\psi(t)=t^2/(1+|t|)$ and
$N(Z)=(\mathbb E\psi(Z))^{1/2}$. The even function $\psi$ is convex
and $1$-Lipschitz. Thus $N$ contracts under conditional expectation by Jensen,
and it satisfies the triangle inequality: the function
$t/\sqrt{1+t}$ on $t\ge0$ is increasing and subadditive, so apply the
$L^2$ triangle inequality. Also $\psi(t)\le2(t+\exp(-t)-1)$, by
integrating $1-\exp(-s)\ge s/(1+s)$ for $t\ge0$ and by the exponential
series for $t<0$.

Write $\ell(A\mid B)=-\log p(A\mid B)$ on a draw, and
$\imath(A;B\mid Z)=\ell(A\mid Z)-\ell(A\mid B,Z)$.
For a log likelihood ratio $j=\log(p/p')$ under $p$, with $p'$
positive on the support of $p$,
$\mathbb E\exp(-j)\le1$, so $N(j)^2\le2\mathbb E j$. This applies to
each information density, by comparison with the conditionally
independent law. In particular, for a sum $R$ of at most $n\ge1$
such densities and a nonnegative variable $U$,
\begin{equation}\label{eq:cost}
 \mathbb E\psi(R+U)\le 2n\,\mathbb E(R+U).
\end{equation}
Use the triangle inequality and Cauchy--Schwarz for $R$, then the
Lipschitz bound for adding $U$.

Take $K=\{v\}\cup N_T(v)$ in Lemma~\ref{lem:contract}; $W_v$ is
empty. Write $a=\ell(X_v)-d$ and $b_u=\ell(X_u\mid W_u)-d$ for
$u\sim v$. These variables are nonnegative by the atom bound.
Put $R_v=a+\sum_{u\sim v}b_u-md$ and $\theta=\mathbb E R_v\le e$.
We claim
\[
 \mathbb E\psi(R_v)\le2(5m+3)\theta,\qquad
 I(X_v;X_u,W_u)\le\theta\quad(u\sim v).
\]
First change each conditioning tuple $W_x$ to $W$, recording
$\imath(X_x;W\mid W_x)$, $x\in K$. Next expand the core sum on $K$
given $W$ by the two chain rules~\eqref{eq:core-tree}
and~\eqref{eq:core-witness}, rooted at $v$. These are pointwise
identities with every error retained: replace each conditional entropy
by $\ell$ and each mutual information by $\imath$. The chain rule
holds for conditional probabilities, and the shift in
\eqref{eq:core-shift} is exactly $d$ on every supported outcome by
uniformity, privacy and recovery. Indeed the shift in information
density on that outcome is
\[
 \ln\frac{p(s\mid u,v,w)p(s\mid w)}{p(s\mid u,w)p(s\mid v,w)}=\ln q.
\]
Thus we have at most $m+1$ initial
densities, $m$ edge and at most $m$ other tree densities, $2(m+1)$
witness densities and the nonnegative $\ell(X_K\mid S,Y_K,W)$.
Apply~\eqref{eq:cost}. Moreover $I(X_v;W)$ and
$I(X_v;X_u\mid W)$ both occur among their expectations, and their
sum dominates $I(X_v;X_u,W_u)$.

Replace $b_u$ by $\widehat b_u=\min(b_u,md)$ to form $\widehat R_v$.
If anything changes, $0\le\widehat R_v\le R_v$; otherwise equality
holds. By Pinsker's inequality applied to $(X_u,W_u)$ given $X_v$
and then averaging the squared bound,
\[
 \big\|\mathbb E(\widehat b_u\mid X_v)-\mathbb E\widehat b_u\big\|_2
 \le md\sqrt{\theta/2}.
\]
Take the conditional expectation of $\widehat R_v$ given $X_v$,
subtract its mean and then subtract the $m$ centered branch terms.
Since $N(Z)\le\|Z\|_2$ we get
\[
 N(\ell(X_v)-h_v)\le2N(\widehat R_v)+m^2d\sqrt{\theta/2}
 \le\sqrt{K_m e}.
\]
The factor two uses Jensen's inequality for both means. A shift by
$h_v-\log M$ costs at most $\tau$ for the expectation of $\psi$ by
\eqref{eq:prior}. Thus for $Z=\ell(X_v)-\log M$,
$\mathbb E\psi(Z)\le\nu_v$.

Finally put $f(t)=\mathbf1_{\{t\le1\}}\exp t$. One has
$|f(t)-1-t|\le4\psi(t)$ and $(f(t)-1)^2\le6\psi(t)$.
On $[-1,1]$ use Taylor's theorem and
$|\exp t-1|\le(\exp(1)-1)|t|$; outside it use
$\psi(t)\ge |t|/2$ and $|f(t)-1|\le1$.
Now $\mathbb E f(Z)=|A_v|/M$ and $\Pr(Z>1)\le2\nu_v$.
This proves~\eqref{eq:trim}. The $\ell^1$ distance from $p_v$ to
$\mathbf1_{A_v}/M$ is $\mathbb E|f(Z)-1|\le\sqrt{6\nu_v}$.
Renormalization costs at most $\tau+4\nu_v$ more.
\end{proof}

\section{Proof of Lemma~\ref{lem:product}}\label{app:clip}
All logarithms of probabilities in this proof refer to the original
law $P$, not the submeasure $G$. Put
$s_1=-\mathbb E U$, $s_2=-\mathbb E V$, $\theta=s_1+s_2$.
By the share cap and Lemma~\ref{lem:approx-contract} applied at $j$
in the tree $C-i$ with $k-1$ vertices,
\[
 s_1\le t_1:=\varepsilon d,\quad
 s_2\le t_2:=(k-1)\varepsilon d+2(k-2)L.
\]
Indeed $Z$ consists precisely of the other witnesses in that tree.
Neither the excess nor $\theta$ is assumed nonnegative.

\emph{Surplus over the atom cap.} Keeping $DA$-correct outcomes and
imposing $P'(s,u)\le P(D=u)/q$ costs at most $b$ and gives
$P'(A=a)\le1/q$ by summing over $u$. The same comparison for $BE$
using $(E,Z)$ gives
\[
 \sum_a(p_A(a)-1/q)_+\le b,\quad
 \mathbb E_Z\sum_v(p_Z(v)-1/q)_+\le b.
\]
These separate comparisons require no additional deletion from $G$.
For $1\le z\le q$, $z\ln z\le(1+d)(z-1)$ by integration. Hence,
with $a_*=(1+d)b$,
\[
 \mathbb E(U-(1-1/k)d)_+,\quad \mathbb E(V-d/k)_+\le a_*.
\]
Both terms are bounded separately. For $N=P-G$ this gives
$\mathbb E_N T_+\le dr+2a_*$, using unnormalized integrals.

\emph{Two losses.} Under $Q=P_A P_{B,Z}$ the variables $U,V$ are
independent with their original marginal laws. Put
\[
 \Phi(t)=2(e^{t/2}-1)-t,\quad F(t)=1-(1+t/2)_+^2e^{-t}.
\]
Both are nonnegative. Write $g=(8+5d)b$ and $R=t_1+t_2+g$. Then
\begin{equation}\label{eq:two-losses}
\begin{aligned}
 \mathbb E_G\Phi(T)+\mathbb E_N(-T)_+&\le\theta+g\le R,\\
 \mathbb E_Q F(T)&\le\theta+g .
\end{aligned}
\end{equation}
Indeed, $Q_z(a,v)=p_A(a)p_z(v)$ and $e^T=q^3 Q_z(a,v)$.
By Cauchy--Schwarz and~\eqref{eq:collide},
\[
 q^{3/2}\sum_{a,v}G_z(a,v)\sqrt{Q_z(a,v)}\le1.
\]
Thus the first left side is at most
$2r+\theta+\mathbb E_N T_+\le\theta+g$. For the second, sum
\[
 q^3G_z(a,v)^2-(T+2)G_z(a,v)+Q_z(a,v)
\]
on the support of $Q_z$ and average over $Z$. The result is at most
$\theta+2r+\mathbb E_N T$. Minimizing each quadratic over nonnegative
values of $G_z$ gives the lower bound $Q_z(a,v)F(T)$, including
pairs missing from the true law. In particular $R\ge0$.

\emph{Clipping.} Write $\bar u=\max(-1,\min(1,u))$. We claim
$F(t)\ge\min(t^2,4)/9$. For $|t|\le2$ differentiation gives
\[
 F(t)/t^2=\tfrac12\int_0^1 s(1+st/2)\exp(-st)\,ds
\]
with the continuous value at zero. On $[0,2]$ the integrand decreases
with $t$ and $F(2)/4>1/9$. On $[-2,0]$ the factor after $s$ is at
least $1-s^2$: put $r=-st/2\in[0,s]$ and use
$(1-r)(1+2r)\ge1-r^2$. Outside $[-2,2]$ use
monotonicity away from zero. By oddness and contraction of clipping,
$|\bar U+\bar V|\le\min(|T|,2)$, so independence under $Q$ gives
\[
 \operatorname{Var}(\bar U)+\operatorname{Var}(\bar V)\le9R .
\]

If $\mu_U\ge0$ then $\Pr(U<-1)\le\operatorname{Var}(\bar U)$ and
\[
 (-1-U)_+\le d\mathbf1_{\{U<-1\}}+(V-d)_++(-1-T)_+ .
\]
The last term has expectation at most $2R$ by~\eqref{eq:two-losses}:
use $(-1-t)_+\le2\Phi(t)$ on $G$ and $(-1-t)_+\le(-t)_+$ on $N$.
For the former inequality minimize $2\Phi(t)+1+t$ on $t\le-1$.
If $\mu_U<0$, bound $(U-1)_+$ by
$d\mathbf1_{\{U>1\}}+(U-d)_+$ and use the opposite tail. Thus
$|\mu_U|\le |s_1|+d\operatorname{Var}(\bar U)+a_*+2R$, and similarly
for $V$. As $s_1+s_2\ge-g$,
\begin{align*}
 |s_1|+|s_2|&\le g+2\max(0,t_1,t_2)\\
 &\le g+2R+4(k-2)L/k,
\end{align*}
since $t_1\le R/k$ and $t_2\le(k-1)R/k+2(k-2)L/k$.
Now $g+2a_*\le2 C_0 b$ and $W=R+4(k-2)L/(kC_0)+2b$.
Adding the mean bounds and using the variance estimate
proves~\eqref{eq:clipped}.

Finally $T-(\bar U+\bar V)\le T_+\mathbf1_{\{|U|>1\text{ or }|V|>1\}}$.
The indicated event has probability at most $J$. On $G$ use
$T_+^2\le4\Phi(T)$ and Cauchy--Schwarz; on $N$ use the surplus
bound. Thus
\[
 -\mu_U-\mu_V\le\theta+2\sqrt{RJ}+\mathbb E_N T_+
 \le W+2\sqrt{WJ},
\]
as claimed.

\section*{Use of AI tools}
The author used OpenAI ChatGPT and Codex, including GPT-6.3 Astra and
GPT-6.2 Sol, and OpenAI models through Prime Agent. These tools assisted
with the literature search and comparison in Section~\ref{sec:intro},
generated and revised text throughout the manuscript including the
abstract and appendices, proposed mathematical arguments and checked derivations in
Sections~\ref{sec:limits}--\ref{sec:blocks}, and generated and reviewed
Lean proofs and Python programs described in Section~\ref{sec:verification}.
The author directed the work and is responsible for its content.

\section*{Data availability and licensing}
The supplementary material contains the Lean sources, pinned dependency
manifest, proof index, audit instructions and programs for the finite
checks. The programs generate their examples and require no external data.

The article, its \LaTeX{} source and the original non-code material
are licensed under CC BY 4.0. The author's original code, including
the Lean proofs and verification scripts, is licensed under the MIT
License. Third-party material retains its original terms.

\def\bibliofont{\normalfont\small}
\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}